\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\SL}{\mathrm{SL}_2(\mathbb{C})}
\newcommand{\PSL}{\mathrm{PSL}_2(\mathbb{C})}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\At}{\widetilde{A}}
\newcommand{\Kh}{\mathrm{Kh}}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\width}{width}
\DeclareMathOperator{\spanop}{span}

\DeclareMathOperator{\ord}{ord}

\begin{document}

\title[Ribbon concordance, volume, and peripheral structure]{Ribbon concordance, simplicial volume,\\ and peripheral structure}
\author{Fereydoun Memarzanjany}
\date{1 January 2027}

\begin{abstract}
Suppose a smooth ribbon concordance in $S^3\times[0,1]$ runs from a knot $K$ at height zero to a knot $J$ at height one with only local minima and saddles. For every nontrivial $K$, the product of rational irreducible factors of the enhanced $A$-polynomial of $K$ meeting infinitely many irreducible $\mathrm{SU}(2)$ peripheral pairs divides the corresponding product for $J$ and has positive meridian width, yielding a shared nonlongitudinal boundary slope. When $K$ is hyperbolic and some field conjugate of its canonical $\mathrm{PSL}_2(\mathbb{C})$ character curve contains infinitely many $\mathrm{SO}(3)$ characters, relative simplicial volume is nondecreasing, with equality for hyperbolic $J$ only under oriented isotopy. For finite connected sums of nontrivial two-bridge and torus knots, full $A$-polynomial divisibility, boundary-slope addition, and simplicial-volume monotonicity hold unconditionally. Adequate lower diagrams force nondecreasing signed crossing counts and Turaev genus.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A smooth concordance annulus $C\subset S^3\times[0,1]$ between knots in the oriented three-sphere is a \emph{ribbon concordance} from $K$ at the lower end to $J$ at the upper end if $\partial C=(J\times\{1\})\sqcup(-K\times\{0\})$ as oriented one-manifolds and the restriction of the height projection $S^3\times[0,1]\to[0,1]$ to $C$ is a Morse function having only local minima (index $0$) and saddle points (index $1$), with no local maxima. Following Gordon's direction convention~\cite[\S1]{Gordon1981} and Agol--Ren~\cite[\S1]{AgolRen2026}, we write $J\ge K$ in this situation. (Some authors, including Agol~\cite[\S1]{Agol2022} and Dunfield--Gong~\cite[\S1]{DunfieldGong2025}, refer to the same surface viewed downward as a ribbon concordance from $J$ to $K$; throughout this paper height increases from $K$ to $J$.) Agol~\cite[Theorem~1.1]{Agol2022} proved Gordon's conjecture that $\ge$ is a partial ordering on ambient isotopy classes of knots.

Because a ribbon concordance builds $J$ from $K$ and a split unlink solely by band fusions, geometric and diagrammatic complexity should not decrease from $K$ to $J$. In 1981 Gordon~\cite[Question~6.4]{Gordon1981} asked whether relative simplicial volume (Gromov norm) of knot exteriors is monotone under ribbon concordance, that is, whether $J\ge K$ implies $\|X_K\|\le\|X_J\|$, and more broadly one asks which geometric, peripheral, and diagrammatic knot invariants behave monotonically under $\ge$; compare Problem~1.53(c) in the K3 problem list~\cite{BKR2026}. When the \emph{upper} knot $J$ is fibered, Agol and Ren~\cite[Theorem~1.4]{AgolRen2026} established $\|X_K\|\le\|X_J\|$. Earlier, Baldwin and Sivek~\cite[Theorem~1.5]{BaldwinSivek2025} bounded the hyperbolic volume of a hyperbolic fibered predecessor $K$ in terms of the volume, genus and a systole lower bound for a hyperbolic fibered $J$, and Dunfield and Gong~\cite[\S7.1]{DunfieldGong2025} reported computational evidence for volume monotonicity across all $1{,}835{,}130$ directed edges of their ribbon concordance graph on knots up to $19$ crossings (including $1{,}420{,}528$ edges with $K$ the unknot).

From the lower end $K$, the exterior $Y=(S^3\times[0,1])\setminus\mathring{\nu}(C)$ is built from $X_K\times[0,1]$ using only four-dimensional $1$-handles and $2$-handles in equal numbers. Consequently $(i_K)_*\colon\pi_1 X_K\to\pi_1 Y$ is injective, $(i_J)_*\colon\pi_1 X_J\to\pi_1 Y$ is surjective, and by Gerstenhaber--Rothaus~\cite{GerstenhaberRothaus1962} as formulated for cobordisms with boundary by Daemi, Lidman, Vela-Vick, and Wong~\cite[Proposition~2.1]{DLVW2022}, every representation of $\pi_1 X_K$ into a compact connected Lie group extends across $\pi_1 Y$. For complex groups we use density instead. Agol~\cite[\S3]{Agol2022} proposed exploiting compact points to study both the main $A$-factor and volume. Compare the conjecture of Chinburg, Reid and Stover~\cite[Conjecture~1.9]{ChinburgReidStover2022} on a real curve of $\SU$ characters in the canonical component with the $\SO$ question for the distinguished projective component in~\cite[Problem~1.85]{BKR2026}. Below we allow a field conjugate of a complex projective component. Dix~\cite[Lemmas~3.1.2 and 3.1.5, Proposition~3.1.8, Theorem~3.3.3 and Corollary~3.3.4]{Dix2024} used compact arcs and Zariski density to study stabilization of descending chains, in particular for hyperbolic two-bridge knots, and asked about dominance on representation components~\cite[Question~5.0.1]{Dix2024}.

For closed hyperbolic integral homology spheres, Mares, Nozaki and Taniguchi~\cite[Theorem~1.3 and Remark~1.4]{MaresNozakiTaniguchi2026} already used extension of a compact representation, field conjugation to holonomy and the bounded volume cocycle to bound simplicial volume across smooth integral homology cobordisms under an instanton hypothesis. We use their volume comparison with a different source of extendibility and with varying filling slopes. See Remark~\ref{rem:closed-cobordism}.

Our lower-knot criteria use peripheral eigenvalues, deformations of surgery holonomy and the bigrading on Khovanov homology. We specify the conventions first.

\begin{definition}\label{def:conventions}
Let $K\subset S^3$ be an oriented knot in the standard oriented three-sphere, and let $X_K=S^3\setminus\mathring{\nu}(K)$ be its compact exterior.
\begin{enumerate}
\item Write $\|X_K\|\in[0,\infty)$ for the relative simplicial volume of $(X_K,\partial X_K)$ and $v_3=1.01494\ldots$ for the hyperbolic volume of a regular ideal tetrahedron in $\HH^3$. When $\operatorname{int} X_K$ admits a complete finite-volume hyperbolic metric, write $\vol(K)=\vol(\operatorname{int} X_K)=v_3\|X_K\|$.
\item Let $(\mu_K,\lambda_K)$ be the standard oriented peripheral basis of $\pi_1(\partial X_K)\cong\Z^2$, where $\mu_K$ is a meridian linking $K$ with $+1$ and $\lambda_K$ is the Seifert-framed longitude oriented parallel to $K$, lying in the kernel of $H_1(\partial X_K;\Z)\to H_1(X_K;\Z)$. A \emph{boundary slope} of $K$ is a slope $p/q\in\Q\cup\{\infty\}$ represented by primitive boundary curves homologous to $p\mu_K+q\lambda_K$ of an essential (incompressible, $\partial$-incompressible, non-boundary-parallel, properly embedded) orientable surface with nonempty boundary in $X_K$. Write $B(K)\subset\Q\cup\{\infty\}$ for the set of boundary slopes of $K$, and for a slope $\alpha=p/q$ write $X_K(\alpha)$ for the Dehn filling killing $p\mu_K+q\lambda_K$. For a one-sided essential surface one can take the frontier of its regular neighborhood, using essentiality of that frontier as the convention. Throughout, $\diam B(K)$ means the diameter of $B(K)\cap\Q$ in $\R$.
\item Let $R^{\mathrm{irr}}(X_K)\subset R_{\SL}(X_K)$ denote the Zariski-open locus of irreducible representations in $\Hom(\pi_1 X_K,\SL)$, and let $\mathcal{E}^{\mathrm{irr}}(K)\subset(\C^*)^2$ denote the set of pairs $(L,M)$ for which there exist $\rho\in R^{\mathrm{irr}}(X_K)$ and a nonzero vector $v\in\C^2$ satisfying $\rho(\lambda_K)v=Lv$ and $\rho(\mu_K)v=Mv$. The \emph{enhanced $A$-polynomial} $\At_K(L,M)\in\Z[L^{\pm1},M^{\pm1}]$ is a primitive squarefree Laurent polynomial cutting out the union of the one-dimensional irreducible components of the Zariski closure $\overline{\mathcal{E}^{\mathrm{irr}}(K)}$ in $(\C^*)^2$ (with $\At_K=1$ if no one-dimensional component exists), defined up to units $\pm L^a M^b$. The \emph{ordinary $A$-polynomial} of Cooper, Culler, Gillet, Long, and Shalen~\cite[\S2.3]{CCGLS1994} is defined by $A_K=\lcm(L-1,\At_K)$~\cite[(1.1), \S2]{BaldwinSivek2026}.
\item Write $\At_K=P_1\cdots P_r$ as a product of primitive irreducible factors in the ring $\Z[L^{\pm1},M^{\pm1}]$. Define the \emph{unitary-rich enhanced factor} $U_K(L,M)\in\Z[L^{\pm1},M^{\pm1}]$ to be the product of those factors $P_i$ whose zero locus $V(P_i)\subset(\C^*)^2$ contains infinitely many simultaneous eigenvalue pairs $(L,M)$ coming from irreducible $\SU$ representations of $\pi_1 X_K$ (with $U_K=1$ for an empty product). For a nonzero Laurent polynomial $F(L,M)=\sum_{h,j} c_{h,j} L^h M^j$, its \emph{meridian width} $\width_M(F)$ is the difference between the maximum and minimum exponents $j$ of $M$ appearing in $F$ with $c_{h,j}\neq 0$. Order Newton polygon lattice coordinates as $(h,j)$, so any edge between $(h_0,j_0)$ and $(h_1,j_1)$ has slope $(j_1-j_0)/(h_1-h_0)$ in $\Q\cup\{\infty\}$.
\end{enumerate}
\end{definition}

Our first theorem applies to an arbitrary lower knot $K$ without geometric or diagrammatic restrictions.

\begin{theorem}\label{thm:unitary-factor}
Let $J\ge K$ be an oriented ribbon concordance of knots in $S^3$.
\begin{enumerate}
\item In $\Z[L^{\pm1},M^{\pm1}]$, one has $U_K\mid U_J$.
\item If $K$ is nontrivial, then $\width_M(U_K)>0$. Consequently $K$ and $J$ share at least one nonlongitudinal boundary slope $s\in(B(K)\cap B(J))\setminus\{0\}$ occurring as a Newton-polygon side slope of $U_K$, $A_K$, and $A_J$; if either $X_K$ or $X_J$ contains no meridional essential surface, then $s\in\Q^\times$ is finite and nonzero.
\item If $\At_K$ is irreducible in $\Q[L^{\pm1},M^{\pm1}]$ and $K$ is nontrivial, then $U_K=\At_K$, whence $\At_K\mid\At_J$ and $A_K\mid A_J$.
\end{enumerate}
\end{theorem}

For a hyperbolic knot $K$, the \emph{canonical curve} $V_0\subset\mathcal{X}_{\PSL}(X_K)$ is the unique irreducible one-dimensional component of the $\PSL$ character variety containing the character of the positively oriented complete hyperbolic holonomy~\cite[\S2.1 and proof of Theorem~3.1]{Dunfield1999}. Applying field automorphisms of $\C$ to an entire character curve before extending Dehn-surgery holonomies across the filled concordance exterior yields our second theorem.

\begin{theorem}\label{thm:volume-rigidity}
Let $J\ge K$ be an oriented ribbon concordance in $S^3$, where $K$ is hyperbolic. Suppose there exists a field automorphism $\sigma\in\Aut(\C)$ such that $\sigma(V_0)$ contains infinitely many characters of $\SO$ representations of $\pi_1 X_K$; this hypothesis holds unconditionally whenever $K$ is a hyperbolic two-bridge knot, and more generally whenever $S^3$ admits a Euclidean cone-manifold structure along $K$ of cone angle at most $\pi$. Then:
\begin{enumerate}
\item For all but finitely many slopes $\alpha\in\Q\cup\{\infty\}$, the Dehn filling $X_K(\alpha)$ is hyperbolic and satisfies
\begin{equation}\label{eq:filling-vol-bound}
  \vol(X_K(\alpha))\le v_3\|X_J(\alpha)\|\le v_3\|X_J\|.
\end{equation}
\item Passing to the limit as $\alpha=p/q$ leaves finite sets of slopes (equivalently $p^2+q^2\to\infty$), one has
\begin{equation}\label{eq:cusp-vol-bound}
  \vol(K)\le v_3\|X_J\|.
\end{equation}
\item If $J$ is also hyperbolic, then equality $\vol(K)=\vol(J)$ holds in~\eqref{eq:cusp-vol-bound} if and only if $J$ and $K$ are ambiently isotopic as oriented knots in $S^3$.
\end{enumerate}
\end{theorem}

Our third theorem unifies peripheral curve divisibility, boundary-slope addition, and simplicial-volume monotonicity across arbitrary finite connected sums of two-bridge and torus knots, answering Gordon's Question~6.4 unconditionally whenever the lower knot belongs to this class (for an arbitrary upper knot $J$).

\begin{theorem}\label{thm:connected-sums}
\begin{enumerate}
\item Let $K=K_1\#\cdots\#K_m$ ($m\ge 1$) be a finite connected sum in which each summand $K_r$ is either a nontrivial two-bridge knot or a nontrivial torus knot, of either chirality. Then $U_K=\At_K$. Consequently, for every oriented ribbon concordance $J\ge K$:
\begin{enumerate}
\item $\At_K\mid\At_J$ and $A_K\mid A_J$ in $\Z[L^{\pm1},M^{\pm1}]$;
\item for every choice of boundary slopes $s_r\in B(K_r)$ ($1\le r\le m$), the sum $s_1+\cdots+s_m$ lies in $B(J)\cap\Q$; and
\item $\|X_K\|\le\|X_J\|$.
\end{enumerate}
\item More generally, if $K=H_1\#\cdots\#H_k\#K'$ where $H_1,\ldots,H_k$ ($k\ge 1$) are hyperbolic two-bridge knots and $K'$ is an arbitrary knot in $S^3$, then every oriented ribbon concordance $J\ge K$ satisfies
\begin{equation}\label{eq:additive-vol-bound}
  \sum_{r=1}^k \vol(H_r)\le v_3\|X_J\|.
\end{equation}
\end{enumerate}
\end{theorem}

In Proposition~\ref{prop:dominance} we also answer Dix's representation-dominance question~\cite[Question~5.0.1]{Dix2024} affirmatively on every component of $R_{\SL}(X_K)$ when $K$ is a nontrivial two-bridge or torus knot. Levine and Zemke~\cite[Theorem~1 and Corollaries~3--4]{LevineZemke2019} already obtained monotonicity of Khovanov width and a crossing result for alternating knots. We combine their injection with Dasbach and Lowrance~\cite[Theorems~2.4, 3.1 and 4.1]{DasbachLowrance2020} to control each crossing sign and Turaev genus from an adequate lower diagram, with no condition on the upper diagram. For a knot diagram $D$, write $p(D)$ and $m(D)$ for its numbers of positive and negative crossings, $c(D)=p(D)+m(D)$, $a(D)$ and $b(D)$ for the numbers of circles in its all-$A$ and all-$B$ resolutions, and $g(D)=\frac12(2+c(D)-a(D)-b(D))$ for its Turaev surface genus, with knot minima $c(K)$ and $g_T(K)$ (see Section~\ref{sec:crossings} for complete definitions).

\begin{theorem}\label{thm:crossings-turaev}
Let $J\ge K$ be an oriented ribbon concordance of knots in $S^3$.
\begin{enumerate}
\item Suppose $K$ admits an adequate diagram $D$, and let $E$ be any diagram of $J$. Put $\Delta f=f(E)-f(D)$ for $f\in\{p,m,a,b\}$. Then $(\Delta p-\Delta a)/2$ and $(\Delta m-\Delta b)/2$ are integers satisfying
\begin{equation}\label{eq:adequate-differences}
  0\le \frac{\Delta p-\Delta a}{2}\le \Delta m,\qquad
  0\le \frac{\Delta m-\Delta b}{2}\le \Delta p.
\end{equation}
In particular, $p(E)\ge p(D)$, $m(E)\ge m(D)$, and
\begin{equation}\label{eq:turaev-crossing}
  0\le g_T(J)-g_T(K)\le c(J)-c(K).
\end{equation}
Thus every alternating lower knot $K$ (including every two-bridge knot) satisfies $c(J)\ge c(K)+g_T(J)$ for arbitrary $J$. If $c(J)=c(K)$, then every minimal-crossing diagram $E$ of $J$ is adequate and has $(p(E),m(E),a(E),b(E))=(p(D),m(D),a(D),b(D))$.
\item Independently, using only finite slopes in the diameters, if $K$ is a nontrivial two-bridge knot and $J$ is a Montesinos knot without $1/0$-tangles, then $2c(K)=\diam B(K)\le\diam B(J)\le 2c(J)$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:scope-limits}
For the unknot $U$ the applicable inequalities give only the trivial bounds $U_U=\At_U=1$, $\|X_U\|=0$ and $c(U)=g_T(U)=0$. The results leave open the slice--ribbon question, general volume monotonicity and general crossing-number monotonicity.
\end{remark}

\section{Methodology}\label{sec:methods}

This manuscript consolidates and extends two private project drafts developed under the direction of Fereydoun Memarzanjany, who specified the research questions, target scope, methodological constraints, and editorial requirements.

The following tools contributed to the research and writing.
\begin{itemize}
\item Anthropic Claude Opus 5.6 developed the initial character-extension and single-knot filling arguments. Earlier reviews with this model suggested the surgery approach to common factors and a two-bridge sum extension.
\item OpenAI GPT models including GPT-6.3 Astra reviewed the sources and early proofs, traced the preceding volume argument, developed the meridian-width, mixed-sum peripheral and adequate-diagram arguments, and wrote computational controls.
\item Google Gemini 4 Carbon (high reasoning effort) drafted the synthesis, refined the treatment of reducible summands, developed the balanced representation curves and additive volume argument, and conducted bibliographic, symbolic and numerical checks.
\item OpenAI GPT-6.3 Astra Max reviewed that draft, checked sources and computations, revised the density, boundary-slope and grading arguments, supplied the mod-two branch and ideal-vertex volume proofs below, and rebuilt the paper. Later Astra reviews corrected the attribution of Conjecture~1.9 and two citation locators.
\end{itemize}

\noindent\textbf{Verification boundaries and data availability.}
No computation is an assumption of a proof. Section~\ref{sec:checks} details the private controls and related external Lean results. No formal verification of the results of this paper is claimed.

\section{Concordance exteriors, compact extensions, and character density}\label{sec:extension}

Let $C\subset S^3\times[0,1]$ be an oriented ribbon concordance from $K$ at height $0$ to $J$ at height $1$, and choose an open tubular neighborhood $\mathring{\nu}(C)$ meeting $S^3\times\{0\}$ in $\mathring{\nu}(K)$ and $S^3\times\{1\}$ in $\mathring{\nu}(J)$. Its compact four-dimensional exterior
\[
  Y=(S^3\times[0,1])\setminus\mathring{\nu}(C)
\]
is an oriented cobordism relative to boundary between $X_K$ and $X_J$, whose side boundary $\partial_{\mathrm{side}}Y=\partial\nu(C)\cong C\times S^1\cong S^1\times S^1\times[0,1]$ is a product of a torus with $[0,1]$. Write $i_K\colon X_K\hookrightarrow Y$ and $i_J\colon X_J\hookrightarrow Y$ for the inclusions of the two ends.

\begin{lemma}\label{lem:exterior-topology}
Let $Y$ be the exterior of an oriented ribbon concordance $J\ge K$.
\begin{enumerate}
\item $Y$ is an integral homology cobordism from $X_K$ to $X_J$, with $H_1(Y;\Z)\cong\Z$ generated by $[i_K(\mu_K)]=[i_J(\mu_J)]$. Moreover, up to simultaneous conjugation in $\pi_1 Y$, $(i_K)_*(\mu_K)=(i_J)_*(\mu_J)$ and $(i_K)_*(\lambda_K)=(i_J)_*(\lambda_J)$.
\item The map $(i_K)_*\colon\pi_1 X_K\to\pi_1 Y$ is injective, $(i_J)_*\colon\pi_1 X_J\to\pi_1 Y$ is surjective, and for every compact connected Lie group $U$, every homomorphism $\pi_1 X_K\to U$ extends to $\pi_1 Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Alexander duality in $S^3\times[0,1]$ (or Mayer--Vietoris on $S^3\times[0,1]=Y\cup\nu(C)$ along $C\times S^1$), the inclusions $i_K$ and $i_J$ are integral homology equivalences, so $H_*(Y,X_K;\Z)=0$ and $H_1(Y;\Z)\cong H_1(X_K;\Z)\cong\Z$ generated by the meridian class. Transporting the boundary frame along the product collar $\partial_{\mathrm{side}}Y\cong T^2\times[0,1]$ identifies $(i_K)_*(\mu_K)$ with $(i_J)_*(\mu_J)$ and $(i_K)_*(\lambda_K)$ with $(i_J)_*(\lambda_J\mu_J^k)$ for some integer $k\in\Z$, after choosing a path along $C$ joining the basepoints. Passing to $H_1(Y;\Z)$, both $\lambda_K$ and $\lambda_J$ vanish because they bound Seifert surfaces in $X_K$ and $X_J$, while $[\mu_J]$ generates $\Z$. Hence $k[\mu_J]=0$ forces $k=0$, proving~(1).

For~(2), since the height function on $C$ has $b$ index-$0$ minima and $b$ index-$1$ saddles (as $\chi(C)=0$) and no local maxima, $Y$ is obtained from $X_K\times[0,1]$ by attaching $b$ four-dimensional $1$-handles and $b$ four-dimensional $2$-handles. Turning the height function upside down, $Y$ is obtained from $X_J\times[0,1]$ using only four-dimensional $2$-handles and $3$-handles, so $(i_J)_*$ is surjective on $\pi_1$. From the lower end, $\pi_1 Y$ is presented over $\pi_1 X_K$ by adding $b$ generators $t_1,\ldots,t_b$ and $b$ relations $r_1,\ldots,r_b$ whose exponent matrix in $t_1,\ldots,t_b$ is the boundary operator $C_2(Y,X_K;\Z)\to C_1(Y,X_K;\Z)$ of the acyclic relative handle complex, hence has determinant $\pm1$. Injectivity of $(i_K)_*$ is Gordon's theorem~\cite[Lemma~3.1]{Gordon1981}, and extension of representations into any compact connected Lie group $U$ follows from the Gerstenhaber--Rothaus theorem~\cite[Theorem~1]{GerstenhaberRothaus1962} as established for ribbon homology cobordisms with boundary by Daemi, Lidman, Vela-Vick, and Wong~\cite[Theorem~1.14 and Proposition~2.1]{DLVW2022}.
\end{proof}

For $H=\SL$ or $\PSL$, write $R_H(X)=\Hom(\pi_1 X,H)$ and $\mathcal{X}_H(X)=R_H(X)/\!/H$ for the affine representation and GIT character varieties, with their canonical $\Q$-structures from a finite presentation of $\pi_1 X$. Let $U\subset H$ be the corresponding maximal compact subgroup $\SU$ or $\mathrm{PSU}(2)\cong\SO$. Any field automorphism $\sigma\in\Aut(\C)$ acts on the $\C$-points of these $\Q$-varieties and commutes with $\Q$-morphisms.

\begin{lemma}\label{lem:generic-extension}
Let $J\ge K$ with exterior $Y$, and let $H\in\{\SL,\PSL\}$ with compact subgroup $U\in\{\SU,\SO\}$.
\begin{enumerate}
\item Let $\Gamma\subset R_H(X_K)$ be an irreducible algebraic curve. If $\sigma(\Gamma)$ contains infinitely many representations taking values in $U$ for some $\sigma\in\Aut(\C)$, then all but finitely many representations in $\Gamma$ extend to $R_H(Y)$.
\item Let $V\subset\mathcal{X}_H(X_K)$ be an irreducible algebraic curve containing at least one irreducible character. If $\sigma(V)$ contains infinitely many characters of representations into $U$ for some $\sigma\in\Aut(\C)$, then there is a finite subset $F\subset V$ such that every representation in $R_H(X_K)$ whose character lies in $V\setminus F$ is irreducible and extends to $R_H(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The restriction morphism $\mathrm{res}\colon R_H(Y)\to R_H(X_K)$ and its composition $\chi\circ\mathrm{res}\colon R_H(Y)\to\mathcal{X}_H(X_K)$ with the GIT quotient are morphisms of affine $\Q$-varieties. By Chevalley's theorem, their images $\mathcal{I}_R\subset R_H(X_K)$ and $\mathcal{I}_{\mathcal{X}}\subset\mathcal{X}_H(X_K)$ are constructible and defined over $\Q$, hence invariant under $\Aut(\C)$. By Lemma~\ref{lem:exterior-topology}(2), $R_U(X_K)\subset\mathcal{I}_R$ and $\chi(R_U(X_K))\subset\mathcal{I}_{\mathcal{X}}$.

In~(1), $\mathcal{I}_R\cap\sigma(\Gamma)$ is a constructible subset of the irreducible curve $\sigma(\Gamma)$ containing infinitely many points, so it is cofinite in $\sigma(\Gamma)$. Applying $\sigma^{-1}$ shows that $\mathcal{I}_R\cap\Gamma=\sigma^{-1}(\mathcal{I}_R\cap\sigma(\Gamma))$ is cofinite in $\Gamma$.

In~(2), $\mathcal{I}_{\mathcal{X}}\cap\sigma(V)$ is likewise infinite and constructible in the irreducible curve $\sigma(V)$, hence cofinite; applying $\sigma^{-1}$ gives a cofinite subset $\mathcal{I}_{\mathcal{X}}\cap V$ of $V$. Reducible representations form a closed invariant set by projecting the closed incidence of common fixed points from the product with $\mathbb{P}^1$. Its image under the reductive affine quotient is closed. Thus on $V$, which contains an irreducible character, the reducible characters form a finite set $F_{\mathrm{red}}$. Put $F=(V\setminus\mathcal{I}_{\mathcal{X}})\cup F_{\mathrm{red}}$. For any $\rho\in R_H(X_K)$ with $\chi(\rho)\in V\setminus F$, $\rho$ is irreducible and there exists $\widehat{\rho}_0\in R_H(Y)$ whose restriction $\rho_0=\mathrm{res}(\widehat{\rho}_0)$ has the same irreducible character $\chi(\rho_0)=\chi(\rho)$. Since an irreducible representation into $\SL$ or $\PSL$ is determined up to $H$-conjugation by its character, $\rho=g\rho_0 g^{-1}$ for some $g\in H$, and $g\widehat{\rho}_0 g^{-1}\in R_H(Y)$ extends $\rho$.
\end{proof}

\begin{proposition}\label{prop:arcs}
Let $K\subset S^3$ be a nontrivial two-bridge knot or a nontrivial torus knot. Then every irreducible component of $\mathcal{X}_{\SL}(X_K)$ containing an irreducible character is a one-dimensional curve that contains an infinite real-analytic arc of irreducible $\SU$ characters.
\end{proposition}

\begin{proof}
Suppose first that $K=b(p,q)$ is a nontrivial two-bridge knot, presented with $p>1$ odd and $q$ odd with $|q|<p$ and coprime to $p$. In Schubert's two-bridge presentation $\pi_1 X_K=\langle a,b\mid wa=bw\rangle$ on upper-bridge meridians $a,b$, write $w=a^{e_1}b^{e_2}\cdots a^{e_{p-2}}b^{e_{p-1}}$ with $e_j=(-1)^{\lfloor jq/p\rfloor}$. Put $x=\tr a=\tr b$ and $z=\tr(ab)$. By L\^{e}'s description as proved in L\^{e}--Tran with Huynh~\cite[Appendix~A, opening description and proofs of Propositions~A.1--A.2]{LeTran2015}, the nonabelian characters of $\pi_1 X_K$ in $\SL$ form the zero locus in $\C^2$ of a polynomial $\Phi(x,z)\in\Z[x,z]$ which is monic in $z$ of degree $d=(p-1)/2$ and satisfies
\begin{equation}\label{eq:riley-x0}
  \Phi(0,z)=\prod_{j=0}^{d-1}\left(z-2\cos\frac{(2j+1)\pi}{p}\right).
\end{equation}
Because $\Phi$ is monic in $z$, every complex irreducible factor $F(x,z)$ of $\Phi(x,z)$ has constant nonzero leading coefficient in $z$ and positive $z$-degree. Consequently $V(F)$ is a curve meeting the line $x=0$ at some root $z_j(0)=2\cos((2j+1)\pi/p)\in(-2,2)$, which is a simple root of $\Phi(0,z)$. By the implicit function theorem, $V(F)$ has a unique smooth local branch $z=z_j(x)$ through $(0,z_j(0))$; since $\Phi$ has real coefficients and $z_j(0)\in\R$, $z_j(x)$ is real for small real $x$ and satisfies $x^2-2<z_j(x)<2$ on an open interval $(-\varepsilon,\varepsilon)$. Identifying $\SU$ with the group of unit quaternions, two unit quaternions $q_a,q_b$ of common real part $x/2$ ($|x|<2$) have $\tr(q_a q_b)=2\operatorname{Re}(q_a q_b)=\frac12 x^2-2(1-\frac14 x^2)\cos\theta$, where $\theta\in[0,\pi]$ is the angle between their imaginary parts. As $\theta$ varies over $(0,\pi)$, $\tr(q_a q_b)$ sweeps the open interval $(x^2-2,2)$ via noncommuting, hence irreducible, $\SU$ pairs. Since $(\tr a,\tr b,\tr(ab))=(x,x,z_j(x))$ uniquely determines an irreducible $\SL$ conjugacy class, this irreducible $\SU$ pair realizes the knot character $(x,z_j(x))\in V(F)$.

Suppose next that $K=T(p,q)$ is a nontrivial torus knot, so $\pi_1 X_K=\langle a,b\mid a^p=b^q\rangle$ with $|p|,|q|\ge 2$ coprime. On any irreducible $\SL$ representation $\rho$, the element $\rho(a)^p=\rho(b)^q$ commutes with the entire irreducible image, hence equals $\eta I$ with $\eta\in\{\pm1\}$ by Schur's lemma, while neither $\rho(a)$ nor $\rho(b)$ is $\pm I$. Thus $\tr\rho(a)=2\cos(k\pi/|p|)$ and $\tr\rho(b)=2\cos(\ell\pi/|q|)$ for integers $0<k<|p|$ and $0<\ell<|q|$ satisfying $(-1)^k=(-1)^\ell=\eta$. Conversely, for each such pair $(k,\ell)$, any two matrices $A,B\in\SL$ of traces $2\cos(k\pi/|p|)$ and $2\cos(\ell\pi/|q|)$ satisfy $A^p=B^q=\eta I$, and $z=\tr(AB)$ parametrizes an affine line $V_{k,\ell}\cong\mathbb{A}^1$ of characters. Choosing $A,B\in\SU$ in those elliptic conjugacy classes and varying the angle $\theta\in(0,\pi)$ between their rotation axes sweeps a nondegenerate open real interval of irreducible $\SU$ characters on $V_{k,\ell}$.
\end{proof}

Proposition~\ref{prop:arcs} and Lemma~\ref{lem:generic-extension}(2) show that for two-bridge and torus knots, extendible characters are cofinite on every nonabelian character component. Answering Dix's Question~5.0.1~\cite{Dix2024} requires lifting this density from $\mathcal{X}_{\SL}(X_K)$ to every component of the representation variety $R_{\SL}(X_K)$ itself, including across nonabelian reducible representations.

\begin{proposition}\label{prop:dominance}
Let $K$ be a nontrivial two-bridge knot or a nontrivial torus knot, and let $J\ge K$ with exterior $Y$. Then the restriction morphism $\mathrm{res}\colon R_{\SL}(Y)\to R_{\SL}(X_K)$ has image containing a dense Zariski-open subset of every irreducible component of $R_{\SL}(X_K)$.
\end{proposition}

\begin{proof}
Put $\mathcal{I}_R=\mathrm{res}(R_{\SL}(Y))$. It suffices to prove global Zariski density. Indeed, the complement of the other components in any given component is open in the whole variety and dense in the component. There a dense constructible image contains a dense open subset by Chevalley's theorem and constructibility. Every abelian representation extends via $H_1(X_K;\Z)\cong H_1(Y;\Z)$.

Every nonabelian representation $\rho_*$ has character $\chi(\rho_*)$ lying on one of the curves $V\subset\mathcal{X}_{\SL}(X_K)$ described in Proposition~\ref{prop:arcs}: for two-bridge knots this is part of~\cite[Appendix~A, opening]{LeTran2015}, and for torus knots it holds because if $\rho_*(a)$ and $\rho_*(b)$ do not commute, neither can be scalar and their common power $\rho_*(a)^p=\rho_*(b)^q$ lies in the simultaneous centralizer $\{\pm I\}$ of a noncommuting pair in $\SL$. Here a nonscalar $2$-by-$2$ matrix has commutative centralizer. The quotient on irreducibles is geometric and Zariski open, since the saturation of any open set is a union of translates. Thus any open neighborhood of an irreducible representation has character image meeting the corresponding $V$ in a nonempty open set. This meets the cofinite set of extendible irreducible characters by Lemma~\ref{lem:generic-extension}(2). Conjugation invariance supplies an extendible representation in the neighborhood.

Suppose finally that $\rho_*$ is nonabelian and reducible. Claim that $\rho_*(a)$ has distinct eigenvalues. For a torus knot, $\rho_*(a)^p=\pm I$ makes $\rho_*(a)$ diagonalizable of order dividing $2|p|$, and since $\rho_*(a)\neq\pm I$ its eigenvalues are distinct roots of unity. For a two-bridge knot, $a$ and $b$ are conjugate meridians, so $\tr\rho_*(a)=\tr\rho_*(b)$; if this common trace were $\pm2$, then in an upper-triangular basis for $\rho_*$ both $\rho_*(a)$ and $\rho_*(b)$ would have diagonal $(\pm1,\pm1)$ (as $[a]=[b]$ in $H_1(X_K;\Z)$) and would therefore commute, contradicting nonabelianity. Thus $x_*=\tr\rho_*(a)\neq\pm2$. Choose an eigenbasis of $\C^2$ in which $\rho_*(a)=\operatorname{diag}(s_*,s_*^{-1})$ ($s_*\neq s_*^{-1}$), ordered and rescaled so that the invariant line of $\rho_*$ is $\C\binom{1}{0}$ and the $(0,1)$-entry of $\rho_*(b)$ equals $1$. Near $(x_*,y_*,z_*)=(\tr\rho_*(a),\tr\rho_*(b),\tr\rho_*(ab))$, choosing the holomorphic branch of $s$ through $s_*$ with $s+s^{-1}=x$, the explicit local section
\begin{equation}\label{eq:local-section}
\begin{aligned}
  A(x,y,z) &= \begin{pmatrix}s & 0 \\ 0 & s^{-1}\end{pmatrix},\qquad
  u = \frac{z-s^{-1}y}{s-s^{-1}},\\
  B(x,y,z) &= \begin{pmatrix}u & 1 \\ u(y-u)-1 & y-u\end{pmatrix},
\end{aligned}
\end{equation}
satisfies $\det B=1$, $\tr A=x$, $\tr B=y$, $\tr(AB)=z$, $A(x_*,y_*,z_*)=\rho_*(a)$, and $B(x_*,y_*,z_*)=\rho_*(b)$. Choosing a sequence of extendible irreducible characters $(x_n,y_n,z_n)\in V$ converging to $(x_*,y_*,z_*)$, each matrix pair $(A,B)$ evaluated at $(x_n,y_n,z_n)$ has the same character as an extendible irreducible knot representation $\rho_n$, hence is $\SL$-conjugate to $\rho_n$ (so it satisfies the defining two-generator relation of $\pi_1 X_K$ and belongs to $\mathcal{I}_R$) and converges as $n\to\infty$ to $\rho_*$. Such a sequence exists even at a singular point, by taking any branch of the curve there and omitting finitely many points. This proves the claimed density.
\end{proof}

\section{Unitary peripheral curves and common boundary slopes}\label{sec:unitary}

Before proving Theorem~\ref{thm:unitary-factor}, we record the basic algebraic-geometric structure of the peripheral eigenvalue locus $\mathcal{E}^{\mathrm{irr}}(K)\subset(\C^*)^2$ from Definition~\ref{def:conventions}(3).

\begin{lemma}\label{lem:peripheral-closure}
For every oriented knot $K\subset S^3$:
\begin{enumerate}
\item The set $\mathcal{E}^{\mathrm{irr}}(K)\subset(\C^*)^2$ is constructible, invariant under $\Aut(\C/\Q)$ and under simultaneous inversion $(L,M)\mapsto(L^{-1},M^{-1})$, and its Zariski closure $\overline{\mathcal{E}^{\mathrm{irr}}(K)}$ has complex dimension at most $1$. Every one-dimensional irreducible component $Z$ of $\overline{\mathcal{E}^{\mathrm{irr}}(K)}$ meets $\mathcal{E}^{\mathrm{irr}}(K)$ in a cofinite Zariski-open subset of $Z$.
\item Every reducible representation $\rho\in R_{\SL}(X_K)$ satisfies $\rho(\lambda_K)v=v$ on any common eigenvector $v$ of $\rho(\lambda_K)$ and $\rho(\mu_K)$, whereas abelian representations realize $(1,M)$ for all $M\in\C^*$. Consequently $A_K(L,M)=\lcm(L-1,\At_K(L,M))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider the incidence locus in $R^{\mathrm{irr}}(X_K)\times\C\mathbb{P}^1\times(\C^*)^2$ defined by
\[
  \mathcal{J}=\bigl\{(\rho,[v],L,M) :
  \rho(\lambda_K)v=Lv,\ \rho(\mu_K)v=Mv\bigr\}.
\]
Because $R^{\mathrm{irr}}(X_K)$ is Zariski-open and defined over $\Q$, $\mathcal{J}$ is a quasi-projective $\Q$-variety, so its projection $\mathcal{E}^{\mathrm{irr}}(K)$ to $(\C^*)^2$ is constructible and $\Aut(\C/\Q)$-invariant by Chevalley's theorem. If either peripheral matrix has distinct eigenvalues, the commuting pair is simultaneously diagonalizable, and its other eigenline gives the inverse pair. Otherwise both eigenvalues are signs and the pair is its own inverse. Under the finite, generically two-to-one trace map of~\cite[\S2.2]{CCGLS1994}, the closure projects to the closure of the peripheral character image of the irreducible representations. This has dimension at most one by~\cite[\S4.5]{CCGLS1994} and~\cite[Lemma~2.1]{DunfieldGaroufalidis2004}. Since $\mathcal{E}^{\mathrm{irr}}(K)$ is constructible, its intersection with each one-dimensional closure component $Z$ is constructible and Zariski-dense, hence cofinite in $Z$.

For~(2), if $\rho\in R_{\SL}(X_K)$ is reducible, then in an upper-triangular basis the $(0,0)$-entry defines an abelian character $\chi\colon\pi_1 X_K\to\C^*$. Because $\lambda_K\in[\pi_1 X_K,\pi_1 X_K]$, one has $\chi(\lambda_K)=1$, so $\rho(\lambda_K)$ is unipotent with sole eigenvalue $L=1$. Conversely, mapping $H_1(X_K;\Z)=\Z\langle\mu_K\rangle$ to $\operatorname{diag}(M,M^{-1})$ realizes $(1,M)$ for every $M\in\C^*$, identifying the reducible curve component with $V(L-1)$ and yielding $A_K=\lcm(L-1,\At_K)$~\cite[\S2]{BaldwinSivek2026}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unitary-factor}]
\emph{Part~(1).} Let $P\in\Z[L^{\pm1},M^{\pm1}]$ be any primitive irreducible factor of $U_K$. By definition, $V(P)$ contains an infinite sequence of distinct pairs $\{(L_n,M_n)\}_{n\ge 1}$ coming from irreducible representations $\rho_n\colon\pi_1 X_K\to\SU$. By Lemma~\ref{lem:exterior-topology}(2), each $\rho_n$ extends to $\widehat{\rho}_n\colon\pi_1 Y\to\SU$. Since $(i_J)_*\colon\pi_1 X_J\to\pi_1 Y$ is surjective, the restriction $\rho'_n=\widehat{\rho}_n\circ(i_J)_*$ has image $\widehat{\rho}_n(\pi_1 Y)\supset\rho_n(\pi_1 X_K)$, which is nonabelian and hence irreducible over $\C$. By Lemma~\ref{lem:exterior-topology}(1), $(\mu_K,\lambda_K)$ and $(\mu_J,\lambda_J)$ are simultaneously conjugate in $\pi_1 Y$, so $\rho'_n$ realizes the same simultaneous peripheral eigenvalue pair $(L_n,M_n)\in\mathcal{E}^{\mathrm{irr}}(J)$.

By Lemma~\ref{lem:peripheral-closure}(1), $\overline{\mathcal{E}^{\mathrm{irr}}(J)}$ consists of $V(\At_J)$ together with at most finitely many isolated points. Discarding those finitely many isolated points, infinitely many $(L_n,M_n)$ lie in $V(P)\cap V(\At_J)$. Since $P$ is irreducible over $\Q$, its complex irreducible factors define a single $\Aut(\C/\Q)$-orbit of irreducible curves $Z_1,\ldots,Z_d\subset(\C^*)^2$. By the pigeonhole principle, some $Z_a$ meets some complex irreducible component $W$ of $V(\At_J)$ in infinitely many points, forcing $Z_a=W\subset V(\At_J)$. Because $\At_J$ has rational coefficients, $V(\At_J)$ is $\Aut(\C/\Q)$-invariant and therefore contains $Z_1\cup\cdots\cup Z_d=V(P)$. Since $P$ and $\At_J$ are squarefree and primitive in the unique factorization domain $\Z[L^{\pm1},M^{\pm1}]$, Gauss's lemma implies $P\mid\At_J$. Moreover, the sequence $\{(L_n,M_n)\}$ witnesses that $V(P)$ contains infinitely many irreducible $\SU$ peripheral pairs of $J$, so $P$ is retained in $U_J$. Distinct primitive irreducibles dividing $U_K$ therefore divide $U_J$, proving $U_K\mid U_J$.

\smallskip
\emph{Part~(2).} Suppose $K$ is nontrivial. To show $\width_M(U_K)>0$, we combine Kronheimer--Mrowka's $1/n$-surgery theorem with a Wirtinger compactness argument adapting Boden~\cite[Theorem~1]{Boden2014} and Dunfield--Garoufalidis~\cite[Theorem~1.1]{DunfieldGaroufalidis2004}. For every integer $n\ge 1$, Kronheimer and Mrowka~\cite[Theorem~1]{KronheimerMrowka2004} construct a homomorphism $\rho_n\colon\pi_1(X_K(1/n))\to\SU$ with noncyclic image. Pulling back to $\pi_1 X_K$ gives $\rho_n\colon\pi_1 X_K\to\SU$; its image is nonabelian (since $\pi_1 X_K$ has cyclic abelianization $\Z$) and therefore irreducible over $\C$ (every reducible subgroup of $\SU$ is diagonalizable into $\mathrm{U}(1)$ and hence abelian). On a common eigenvector $v_n\in\C^2\setminus\{0\}$ of the commuting matrices $\rho_n(\lambda_K)$ and $\rho_n(\mu_K)$, the peripheral eigenvalues $(L_n,M_n)\in(S^1)^2$ satisfy
\begin{equation}\label{eq:surgery-eigenvalues}
  M_n L_n^n = 1.
\end{equation}

We claim that the set $\{L_n : n\ge 1\}\subset S^1$ is infinite. Assume for contradiction that $\{L_n : n\ge 1\}\subseteq\{\zeta_1,\ldots,\zeta_t\}$ is finite. In the compact metric torus $(S^1)^t$, the sequence of power tuples $\{(\zeta_1^k,\ldots,\zeta_t^k)\}_{k\ge 1}$ admits a Cauchy subsequence $k_1<k_2<\cdots$. Given any $\epsilon>0$, setting $n=k_{j+1}-k_j\ge 1$ for sufficiently large $j$ yields $|\zeta_r^n-1|<\epsilon$ for all $1\le r\le t$. In particular $|L_n^n-1|<\epsilon$, so~\eqref{eq:surgery-eigenvalues} gives $|M_n-1|=|1-L_n^n|<\epsilon$. Fix a knot diagram of $K$ with $N\ge 3$ crossings and let $x_1,\ldots,x_N$ be its Wirtinger arc meridians in cyclic order along $K$. Each $X_s=\rho_n(x_s)\in\SU$ is conjugate in $\SU$ to $\operatorname{diag}(M_n,M_n^{-1})$, so its operator norm on $\C^2$ satisfies $\|X_s-I\|_{\mathrm{op}}=|M_n-1|<\epsilon$. Put $d=\max_{1\le r,s\le N}\|X_r-X_s\|_{\mathrm{op}}$. Passing through an undercrossing where $x_{s+1}=z_s^{\pm1}x_s z_s^{\mp1}$ for an overpass generator $z_s\in\{x_1,\ldots,x_N\}$ with $Z_s=\rho_n(z_s)\in\SU$, unitarity of $Z_s$ and the additive commutator identity $[Z_s-I,X_s-Z_s]_{\mathrm{add}}=Z_s X_s-X_s Z_s$ give
\begin{align*}
  \|Z_s X_s Z_s^{-1}-X_s\|_{\mathrm{op}}
    &=\|Z_s X_s-X_s Z_s\|_{\mathrm{op}}
     \le 2\|Z_s-I\|_{\mathrm{op}}\|X_s-Z_s\|_{\mathrm{op}}
     \le 2\epsilon d,\\
  \|Z_s^{-1}X_s Z_s-X_s\|_{\mathrm{op}}
    &=\|X_s Z_s-Z_s X_s\|_{\mathrm{op}}
     \le 2\epsilon d.
\end{align*}
Walking at most $N-1$ steps along $K$ between any two arcs gives $d\le 2(N-1)\epsilon d$. Taking $\epsilon=(4N)^{-1}$ forces $d=0$, so $X_1=\cdots=X_N$ and $\rho_n(\pi_1 X_K)=\langle X_1\rangle$ is cyclic, a contradiction.

Thus $\{L_n : n\ge 1\}$ is infinite. Discarding the finitely many isolated points of $\overline{\mathcal{E}^{\mathrm{irr}}(K)}$, some primitive $\Q$-irreducible factor $P$ of $\At_K$ contains pairs $(L_n,M_n)$ taking infinitely many distinct $L$-values. In particular $P$ contains infinitely many irreducible $\SU$ pairs, so $P\mid U_K$. If $\width_M(P)=0$, then up to a monomial unit $P(L,M)$ would be a nonzero univariate polynomial $f(L)\in\Z[L]$, which has only finitely many roots $L\in\C^*$, contradicting the infinitely many distinct $L$-values on $V(P)$. Hence $\width_M(P)>0$, and additivity of meridian width on products gives $\width_M(U_K)\ge\width_M(P)>0$.

Since $\width_M(U_K)>0$, the Newton polygon $\mathcal{N}(U_K)\subset\R^2$ in coordinates $(h,j)$ for $L^h M^j$ cannot be a single point or a horizontal segment, so it possesses at least one one-dimensional edge (including the segment itself if $\dim\mathcal{N}(U_K)=1$) along which $\Delta j\neq 0$, giving a nonlongitudinal slope $s=\Delta j/\Delta h\in(\Q\cup\{\infty\})\setminus\{0\}$. Because $U_K\mid A_K$ and $U_K\mid U_J\mid A_J$, the Newton polygons $\mathcal{N}(A_K)$ and $\mathcal{N}(A_J)$ decompose as Minkowski sums of $\mathcal{N}(U_K)$ with the Newton polygons of the complementary factors. Supporting both polygons by a linear functional orthogonal to the edge of slope $s$ shows that both $\mathcal{N}(A_K)$ and $\mathcal{N}(A_J)$ have a one-dimensional edge of slope $s$. By the boundary-slope theorem of Cooper, Culler, Gillet, Long, and Shalen~\cite[Theorem~3.4]{CCGLS1994}, $s$ lies in $(B(K)\cap B(J))\setminus\{0\}$. If either $X_K$ or $X_J$ contains no meridional essential surface (that is, $\infty\notin B(K)$ or $\infty\notin B(J)$), then $s\neq\infty$, so $s\in\Q^\times$.

\smallskip
\emph{Part~(3).} If $\At_K$ is irreducible over $\Q$ and $K$ is nontrivial, then $\width_M(U_K)>0$ implies $U_K\neq 1$; since $U_K\mid\At_K$, primitivity forces $U_K=\At_K$ up to Laurent units, so $\At_K\mid U_J\mid\At_J$ and $A_K=\lcm(L-1,\At_K)\mid\lcm(L-1,\At_J)=A_J$.
\end{proof}

\begin{remark}\label{rem:vertical-control}
The qualification allowing $s=\infty$ in Theorem~\ref{thm:unitary-factor}(2) when meridional essential surfaces are not excluded cannot be removed from the surgery relation~\eqref{eq:surgery-eigenvalues} alone: formally, the vertical line $M=i$ meets $M L^n=1$ at $L=\exp(-\pi i/(2n))$ with infinitely many distinct $L$-values as $n\to\infty$, and the Newton segment of the rational polynomial $M^2+1$ has vertical slope $\infty=1/0$. For prime meridionally small knots---including all nontrivial two-bridge knots~\cite[Theorem~1 and Proposition~2]{HatcherThurston1985} and torus knots~\cite[Proposition~1.11]{Hatcher3M}---no essential surface has slope $\infty$, so the shared slope $s$ is automatically finite and nonzero.
\end{remark}

\section{Connected sums of two-bridge and torus knots}\label{sec:sums}

In this section we prove parts~(1)(a) and~(1)(b) of Theorem~\ref{thm:connected-sums} (leaving the simplicial-volume assertions~(1)(c) and~(2) to Section~\ref{sec:volume}). The key representation-theoretic step is to realize all peripheral eigenvalue pairs of every summand simultaneously by irreducible $\SU$ representations over a single punctured open arc of meridian eigenvalues $M\in S^1$ near $i$.

\begin{lemma}\label{lem:arc-realization}
Let $K_0$ be either a nontrivial two-bridge knot or a nontrivial torus knot, of either chirality. There exists an open arc $I_{K_0}\subset S^1$ containing $i$ and a finite subset $E_{K_0}\subset I_{K_0}$ such that for every $M\in I_{K_0}\setminus E_{K_0}$:
\begin{enumerate}
\item Every reducible representation $\rho\in R_{\SL}(X_{K_0})$ with meridian eigenvalue $M$ is abelian and satisfies $\rho(\lambda_{K_0})=I$.
\item For every irreducible representation $\rho\in R^{\mathrm{irr}}(X_{K_0})$ and common eigenline $v\in\C^2\setminus\{0\}$ with $\rho(\mu_{K_0})v=Mv$ and $\rho(\lambda_{K_0})v=Lv$, there exists an irreducible unitary representation $\tilde{\rho}\colon\pi_1 X_{K_0}\to\SU$ satisfying $\tilde{\rho}(\mu_{K_0})=\operatorname{diag}(M,M^{-1})$ and $\tilde{\rho}(\lambda_{K_0})=\operatorname{diag}(L,L^{-1})$.
\item For every fixed $M_0\in\C^*\setminus\{\pm1\}$, only finitely many longitude eigenvalues $L$ occur among representations $\rho\in R_{\SL}(X_{K_0})$ having meridian eigenvalue $M_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Observe first that mirroring a knot in $S^3$ while preserving string orientation replaces $(\mu_{K_0},\lambda_{K_0})$ up to simultaneous inversion by $(\mu_{K_0}^{-1},\lambda_{K_0})$ (equivalently $(\mu_{K_0},\lambda_{K_0}^{-1})$ after conjugating by $\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)\in\SU$). For two-bridge knots the mirror of $b(P,Q)$ is again a two-bridge knot $b(P,-Q)$, while for torus knots mirroring replaces $T(p,q)$ ($2\le p<q$ coprime) by $\overline{T(p,q)}$ and inverts $L$. It therefore suffices to verify~(1)--(3) for $b(P,Q)$ ($P>1$ odd, $Q$ odd, $\gcd(P,Q)=1$) and $T(p,q)$ ($2\le p<q$ coprime).

\smallskip
\emph{Case 1: Two-bridge knots $K_0=b(P,Q)$.}
Use the meridians $a,b$ of Proposition~\ref{prop:arcs}, with $a=\mu_{K_0}$. Reversing both if necessary preserves the three traces.

Next, by Proposition~\ref{prop:arcs} and~\eqref{eq:riley-x0}, $\Phi(x,z)\in\Z[x,z]$ is monic in $z$ of degree $d=(P-1)/2$ and at $x=0$ all $d$ roots $2\cos((2j+1)\pi/P)$ are real, simple, and lie strictly inside $(-2,2)$. Hence there exists $\varepsilon>0$ such that on the component $I_{K_0}$ containing $i$ of $\{e^{i\theta}\in S^1 : |2\cos\theta|<\varepsilon\}$, every root $z\in\C$ of $\Phi(M+M^{-1},z)=0$ is real and satisfies $x^2-2<z<2$, where $x=M+M^{-1}$. A reducible pair has $z=x^2-2$ since both meridians have the same diagonal character in triangular form. A nonabelian such pair would have to satisfy $\Phi=0$, a contradiction. Thus $E_{K_0}=\varnothing$ suffices for~(1). For~(2), let $\rho\in R^{\mathrm{irr}}(X_{K_0})$ have $\rho(a)v=Mv$ and $\rho(\lambda_{K_0})v=Lv$ with $M\in I_{K_0}\setminus E_{K_0}$. Conjugate $\rho$ in $\SL$ so that $\rho(a)=\operatorname{diag}(M,M^{-1})$ with $v=\binom{1}{0}$; since $M\neq\pm1$, $\rho(\lambda_{K_0})$ commutes with $\rho(a)$ and equals $\operatorname{diag}(L,L^{-1})$. The product trace $z=\tr(\rho(a)\rho(b))$ is a root of $\Phi(x,z)=0$, so $x^2-2<z<2$. Put $u=(z-M^{-1}x)/(M-M^{-1})$. Because $|M|=1$ and $z\in\R$, one has $\bar{u}=(Mx-z)/(M-M^{-1})=x-u$ and
\begin{equation}\label{eq:unitary-discriminant}
  1-|u|^2 = 1-u(x-u) = \frac{(2-z)(z-x^2+2)}{4-x^2} > 0.
\end{equation}
Setting $c=\sqrt{1-|u|^2}>0$, the matrices
\[
  \tilde{\rho}(a)=\begin{pmatrix}M & 0 \\ 0 & M^{-1}\end{pmatrix}\in\SU,\qquad
  \tilde{\rho}(b)=\begin{pmatrix}u & c \\ -c & x-u\end{pmatrix}\in\SU
\]
are diagonally conjugate in $\SL$ to $(\rho(a),\rho(b))$ (since both pairs are irreducible with the same $u=\rho(b)_{0,0}$ and off-diagonal product $-c^2=u(x-u)-1$, and diagonal conjugation preserves $\operatorname{diag}(M,M^{-1})$ and $\operatorname{diag}(L,L^{-1})$ while rescaling $\rho(b)_{0,1}$ to $c$). Thus $\tilde{\rho}$ defines an irreducible $\SU$ representation of $\pi_1 X_{K_0}$ with $\tilde{\rho}(\lambda_{K_0})=\operatorname{diag}(L,L^{-1})$, proving~(2). Finally, for any fixed $M_0\neq\pm1$, reducible representations give $L=1$ by Lemma~\ref{lem:peripheral-closure}(2), while irreducible representations satisfy $\Phi(M_0+M_0^{-1},z)=0$, yielding at most $d$ values of $z$ and hence at most $2d=P-1$ diagonal conjugates $\operatorname{diag}(L,L^{-1})$, proving~(3).

\smallskip
\emph{Case 2: Torus knots $K_0=T(p,q)$ ($2\le p<q$ coprime).}
In $\pi_1 X_{K_0}=\langle a,b\mid a^p=b^q\rangle$, choose integers $r,s$ with $rq+sp=1$; then $\mu_{K_0}=a^r b^s$ and $\lambda_{K_0}=a^p\mu_{K_0}^{-pq}$~\cite[\S5.1]{Cornwell2014}. For a reducible representation the invariant line carries a meridian eigenvalue $N=M^{\pm1}$. On that line $a$ and $b$ act by $N^q$ and $N^p$ by abelianization. If $M^{2pq}\neq 1$, the common central power has distinct eigenvalues $N^{pq}$ and $N^{-pq}$. Its centralizer is diagonal in an eigenbasis. Hence the image is abelian, proving~(1) after removing finitely many roots of unity.

For~(2) and~(3), on any irreducible $\rho\in R^{\mathrm{irr}}(X_{K_0})$ one has $\rho(a)^p=\rho(b)^q=\eta I$ with $\eta\in\{\pm1\}$ (and only $\eta=-1$ if $p=2$, since $\rho(a)\neq\pm I$), whence $\rho(\lambda_{K_0})=\eta\rho(\mu_{K_0})^{-pq}$ and $L=\eta M^{-pq}$~\cite[Example~2.13]{BaldwinSivek2026}. In particular at most two values of $L$ (together with $L=1$) occur at any fixed $M_0\neq\pm1$, proving~(3). To realize $L=\eta M^{-pq}$ in $\SU$ near $M=i$ for each allowed sign $\eta$, we select integers $0<k<p$ and $0<\ell<q$ with $(-1)^k=(-1)^\ell=\eta$ such that
\begin{equation}\label{eq:angle-gap}
  \dist\!\left(\frac{rk}{p},\frac12+\Z\right) + \dist\!\left(\frac{s\ell}{q},\frac12+\Z\right) < \frac12.
\end{equation}
Indeed, if $p\ge 3$ is odd, $\gcd(r,p)=1$ implies multiplication by $r$ permutes $\{1,\ldots,p-1\}\bmod p$; the preimages $k_1,k_2\in\{1,\ldots,p-1\}$ of $(p-1)/2$ and $(p+1)/2$ satisfy $k_1+k_2=p$, hence have opposite parity, so the one matching $\eta=(-1)^k$ achieves distance $1/(2p)\le 1/6$. If $p=2$ (so $\eta=-1$), $k=1$ and odd $r$ achieve distance $0$. If $p=2m\ge 4$ is even, $r$ is odd and preserves parity: the preimages of $m$ and $m-1\ge 1$ under $r\bmod p$ have opposite parities $(-1)^m$ and $(-1)^{m-1}$, so the one matching $\eta$ achieves distance $0$ or $1/p\le 1/4$. Applying the same choice to $q$ and noting that at most one of $p,q$ is even gives a sum at most $\frac14+\frac16=\frac{5}{12}<\frac12$, proving~\eqref{eq:angle-gap}. (Class reselection is essential: for $T(7,8)$ with $r=1,s=-1$, the naive choice $k=\ell=1$ gives $\frac17+\frac18$ far from $\frac12$ and admits no traceless meridian, whereas $k=3,\ell=5$ achieves distance $\frac{1}{14}+\frac{1}{8}=\frac{11}{56}<\frac12$.)

Put $\alpha=rk\pi/p$ and $\beta=s\ell\pi/q$, and let $\delta_1,\delta_2\in[0,\pi/2)$ be $\pi$ times the two distances in~\eqref{eq:angle-gap}, so $\delta_1+\delta_2<\pi/2$. Then $|\sin\alpha\sin\beta|-|\cos\alpha\cos\beta|=\cos\delta_1\cos\delta_2-\sin\delta_1\sin\delta_2=\cos(\delta_1+\delta_2)>0$. Taking unit quaternions $q_a,q_b\in\SU$ with eigenangles $k\pi/p$ and $\ell\pi/q$ whose axes make angle $\theta\in(0,\pi)$ gives noncommuting (hence irreducible) pairs satisfying $q_a^p=q_b^q=\eta I$ and
\[
  \tfrac12\tr(q_a^r q_b^s)=\cos\alpha\cos\beta-\cos\theta\sin\alpha\sin\beta.
\]
As $\theta$ varies over $(0,\pi)$, $\frac12\tr\tilde{\rho}(\mu_{K_0})$ sweeps an open interval containing $0$. Conjugating in $\SU$ so $\tilde{\rho}(\mu_{K_0})=\operatorname{diag}(M,M^{-1})$ gives $\tilde{\rho}(\lambda_{K_0})=\eta\operatorname{diag}(M^{-pq},M^{pq})$ for all $M$ on an open intersection arc $I_{K_0}\subset S^1$ about $i$. Setting $E_{K_0}=\{M\in I_{K_0}:M^{2pq}=1\}$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:connected-sums}(1)(a) and~(1)(b)]
Write $K=K_1\#\cdots\#K_m$, so $\pi_1 X_K$ is the iterated amalgamation of $\pi_1 X_{K_1},\ldots,\pi_1 X_{K_m}$ along $\mu=\mu_{K_1}=\cdots=\mu_{K_m}$, with preferred longitude $\lambda_K=\lambda_{K_1}\cdots\lambda_{K_m}$~\cite[Lemma~4.1]{Schilder2025}.

\smallskip
\emph{Proof of $U_K=\At_K$ and~(a).}
First check that $\overline{\mathcal{E}^{\mathrm{irr}}(K)}$ contains no vertical curve component $M=M_0$. If $M_0=\pm1$, then for any $\rho\in R^{\mathrm{irr}}(X_K)$ with meridian eigenvalue $M_0$, normal generation of $\pi_1 X_K$ by $\mu$ forbids $\rho(\mu)=M_0 I$, so $\rho(\mu)$ is conjugate to $\bigl(\begin{smallmatrix}M_0 & 1\\0 & M_0\end{smallmatrix}\bigr)$, whose centralizer in $\SL$ consists of matrices $\bigl(\begin{smallmatrix}\pm1 & *\\0 & \pm1\end{smallmatrix}\bigr)$ allowing only $L\in\{\pm1\}$. If $M_0\neq\pm1$, conjugating $\rho(\mu)$ to $\operatorname{diag}(M_0,M_0^{-1})$ makes its centralizer in $\SL$ strictly diagonal, so $\rho(\lambda_{K_r})=\operatorname{diag}(L_r,L_r^{-1})$ and $L=\prod_{r=1}^m L_r$; by Lemma~\ref{lem:arc-realization}(3) each $L_r$ takes only finitely many values, so $L$ takes only finitely many values at $M_0$. By Lemma~\ref{lem:peripheral-closure}(1), every one-dimensional component $Z$ of $V(\At_K)$ contains infinitely many points of $\mathcal{E}^{\mathrm{irr}}(K)$ and therefore cannot be vertical.

Consequently, on every complex irreducible component $Z$ of $V(\At_K)$, projection to the $M$-coordinate is dominant and $Z\cap\mathcal{E}^{\mathrm{irr}}(K)$ projects onto a set containing a cofinite subset $S_Z\subset\C^*\setminus\{\pm1\}$. Let $I=\bigcap_{r=1}^m I_{K_r}\subset S^1$ and $E=\bigcup_{r=1}^m E_{K_r}$ from Lemma~\ref{lem:arc-realization}. Since $I$ contains an open arc about $i$ and $E$ is finite, $S_Z\cap(I\setminus E)$ is infinite. For each $M\in S_Z\cap(I\setminus E)$, pick $(L,M)\in Z\cap\mathcal{E}^{\mathrm{irr}}(K)$ realized by $\rho\in R^{\mathrm{irr}}(X_K)$ normalized so $\rho(\mu)=\operatorname{diag}(M,M^{-1})$ and $\rho(\lambda_K)=\operatorname{diag}(L,L^{-1})$ with $L=\prod_{r=1}^m L_r$, where $\rho(\lambda_{K_r})=\operatorname{diag}(L_r,L_r^{-1})$. By Lemma~\ref{lem:arc-realization}(1), every reducible restriction $\rho|_{X_{K_r}}$ is abelian with $L_r=1$; since $\rho$ is irreducible on $\pi_1 X_K$, at least one restriction $\rho|_{X_{K_{r_0}}}$ must be irreducible (otherwise every $\rho(\pi_1 X_{K_r})$ would lie in $\langle\operatorname{diag}(M,M^{-1})\rangle$). Replace each irreducible restriction $\rho|_{X_{K_r}}$ by its irreducible $\SU$ realization $\tilde{\rho}_r$ from Lemma~\ref{lem:arc-realization}(2) and each abelian restriction by the diagonal $\SU$ representation $\mu_{K_r}\mapsto\operatorname{diag}(M,M^{-1})$ ($L_r=1$). Since all $\tilde{\rho}_r(\mu_{K_r})=\operatorname{diag}(M,M^{-1})$ match, they amalgamate to a homomorphism $\tilde{\rho}\colon\pi_1 X_K\to\SU$ which is irreducible (as $\tilde{\rho}|_{X_{K_{r_0}}}$ is irreducible) and satisfies $\tilde{\rho}(\lambda_K)=\operatorname{diag}(\prod_r L_r,\prod_r L_r^{-1})=\operatorname{diag}(L,L^{-1})$. Thus every component $Z$ of $V(\At_K)$ contains infinitely many irreducible $\SU$ peripheral pairs, proving $U_K=\At_K$. Theorem~\ref{thm:unitary-factor}(1) then gives $\At_K=U_K\mid U_J\mid\At_J$ and $A_K=\lcm(L-1,\At_K)\mid\lcm(L-1,\At_J)=A_J$.

\smallskip
\emph{Proof of~(b): boundary slopes of summands and their sums.}
We first verify that for each summand $K_r$, every boundary slope $N\in B(K_r)$ is finite ($N\in\Q$) and occurs when $N\neq 0$ as a Newton-polygon side slope of $\At_{K_r}(L,M)$ (and when $N=0$ as the slope of $L-1$).

For a torus knot $K_r=T(p,q)$ ($2\le|p|<q$ coprime, allowing either chirality via the sign of $p$), every essential surface in the Seifert-fibered exterior $X_{K_r}$ is isotopic to a vertical surface or a horizontal surface~\cite[Proposition~1.11]{Hatcher3M}. The annulus above an arc separating the exceptional fibers is essential and has regular-fiber slope $pq$ by the longitude formula, with sign reversed on mirroring. A connected horizontal surface covers the oriented base orbifold. With the induced orientation its boundary components project coherently to the base boundary, so the parallel curves are coherently oriented. Their sum vanishes in $H_1(X_{K_r};\Q)$, forcing slope zero. A Seifert surface of least genus supplies zero. Hence $B(T(p,q))=\{0,pq\}$, and each binomial $LM^{pq}\pm1$ occurring in $\At_{T(p,q)}$ has segment slope $pq$.

For a hyperbolic two-bridge knot $K_r$, Hatcher and Thurston~\cite[Theorem~1 and Proposition~2]{HatcherThurston1985} proved that $B(K_r)\subset\Z\subset\Q$ consists precisely of the finite integers $N_{\mathbf{n}}$ associated with admissible continued-fraction expansions $\mathbf{n}=[n_1,\ldots,n_\ell]$ having $|n_i|\ge 2$. By Ohtsuki's total Culler--Shalen seminorm formula~\cite[Proposition~5.2]{Ohtsuki1994}, with the longitude correction of Boden--Curtis~\cite[Proposition~2.3]{BodenCurtis2012} and Curtis--Ebke--O'Connor~\cite[\S2.2]{CurtisEbkeOConnor2026}, the total seminorm on $H_1(\partial X_{K_r};\R)$ is proportional (with positive constant) to
\begin{equation}\label{eq:ohtsuki-seminorm}
  \|u\mu_{K_r}+v\lambda_{K_r}\|_{\mathrm{CS}}
  \propto -|u| + \sum_{\mathbf{n}} |u-N_{\mathbf{n}}v|\prod_{i=1}^\ell (|n_i|-1).
\end{equation}
Because every weight $\prod_i(|n_i|-1)\ge 1$ is strictly positive, the piecewise-linear function~\eqref{eq:ohtsuki-seminorm} has a genuine bend along the line $u=N_{\mathbf{n}}v$ for every nonzero slope $N=N_{\mathbf{n}}\in B(K_r)\setminus\{0\}$. In the definition in~\cite[\S2.3]{BodenCurtis2012} one adds the degrees on the contributing curves, with positive weights. Using squared trace minus four instead of trace simply doubles the pole orders. On the smooth projective models, passing to a finite cover adjoining the eigenvalues $M,L$ scales pole degrees by the covering degree, where at an ideal place of valuation orders $(a_0,b_0)=(\ord M,\ord L)$ the trace $M^u L^v+M^{-u}L^{-v}$ has pole order $|u a_0+v b_0|$. A bend along $u=Nv$ ($N\neq 0$) therefore forces an ideal place on a nonabelian curve component (as $L=1$ has $b_0=0$ and only bends at $u=0$) satisfying $N a_0+b_0=0$ with $a_0\neq 0$. At that place, $\At_{K_r}(L,M)=\sum c_{h,j}L^h M^j=0$ requires at least two monomials $(h_0,j_0)\neq(h_1,j_1)$ to tie for the minimum valuation $h b_0+j a_0=a_0(j-N h)$, so $\mathcal{N}(\At_{K_r})$ has a supporting face of slope $(j_1-j_0)/(h_1-h_0)=N$. Compare Hoste and Shanahan~\cite[Corollaries~2.4--2.6]{HosteShanahan2010} for the distinct setting of peripheral epimorphisms.

Now let $s_r\in B(K_r)\subset\Q$ ($1\le r\le m$) be arbitrary, and put $S=\sum_{r=1}^m s_r\in\Q$. Since $K_1$ is nontrivial, $\width_M(U_K)>0$ by Theorem~\ref{thm:unitary-factor}(2), so $U_J\neq 1$ and $J$ is nontrivial. If $S=0$, then a minimal-genus Seifert surface in $X_J$ is incompressible and $\partial$-incompressible of slope $0$, so $0\in B(J)$ immediately. Suppose henceforth that $S\neq 0$; then the nonempty subset $R_+=\{r : s_r\neq 0\}\subseteq\{1,\ldots,m\}$ has at least one index.

For each $r\notin R_+$ ($s_r=0$), set $z_r(t)\equiv 1$ and $L_r(t)\equiv 1$, realized for every $t\in(0,1)$ by the abelian representation $\rho_r^{(t)}\colon\pi_1 X_{K_r}\to\SL$ sending $\mu_{K_r}\mapsto\operatorname{diag}(t,t^{-1})$. For each $r\in R_+$, $\mathcal{N}(\At_{K_r})$ has a one-dimensional face of slope $s_r$; by the simultaneous inversion symmetry $(L,M)\mapsto(L^{-1},M^{-1})$ of Lemma~\ref{lem:peripheral-closure}(1), $\mathcal{N}(\At_{K_r})$ is centrally symmetric up to lattice translation, so the linear functional $j-s_r h$ attains its minimum $\nu_r$ on $\operatorname{supp}(\At_{K_r})$ along a one-dimensional face of slope $s_r$. Substituting $M=t\in(0,1)$ and $L_r=t^{-s_r}z_r$ into $\At_{K_r}(L_r,M)$ and dividing by $t^{\nu_r}$ gives
\[
  t^{-\nu_r}\At_{K_r}(t^{-s_r}z_r,t) = f_r(z_r) + \sum_{\delta>0} t^\delta g_{r,\delta}(z_r),
\]
where $\delta$ runs over a finite set of positive rationals and the face polynomial $f_r(z_r)=\sum_{j-s_r h=\nu_r} c_{h,j}z_r^h$ has at least two nonzero terms (as $s_r\in\Q$ is finite, so $\Delta h\neq 0$ along the face) and hence a nonzero root $\zeta_r\in\C^*$. Choose $\eta_r>0$ small enough that the closed disk $|z_r-\zeta_r|\le\eta_r$ lies in $\C^*$ and contains no root of $f_r$ other than $\zeta_r$, so $\min_{|z_r-\zeta_r|=\eta_r}|f_r(z_r)|>0$. By Rouch\'{e}'s theorem, for all sufficiently small $t\in(0,t_0)$ there exists $z_r(t)$ with $|z_r(t)-\zeta_r|<\eta_r$ (in particular $0<c_-\le|z_r(t)|\le C_+<\infty$) satisfying $\At_{K_r}(t^{-s_r}z_r(t),t)=0$.

Because $V(\At_{K_r})\setminus\mathcal{E}^{\mathrm{irr}}(K_r)$ is finite by Lemma~\ref{lem:peripheral-closure}(1) and $(t^{-s_r}z_r(t),t)$ has varying second coordinate $t$, shrinking $t_0\in(0,1)$ ensures that for every $t\in(0,t_0)$ and every $r\in R_+$, $(L_r(t),t)=(t^{-s_r}z_r(t),t)$ is realized by an irreducible representation $\rho_r^{(t)}\in R^{\mathrm{irr}}(X_{K_r})$ conjugated so $\rho_r^{(t)}(\mu_{K_r})=\operatorname{diag}(t,t^{-1})$ and $\rho_r^{(t)}(\lambda_{K_r})=\operatorname{diag}(L_r(t),L_r(t)^{-1})$. Gluing $\rho_1^{(t)},\ldots,\rho_m^{(t)}$ across $\operatorname{diag}(t,t^{-1})$ produces an irreducible representation $\rho^{(t)}\in R^{\mathrm{irr}}(X_K)$ (since $R_+\neq\emptyset$) with longitude eigenvalue $L(t)=\prod_{r=1}^m L_r(t)=t^{-S}Z(t)$, where $Z(t)=\prod_{r=1}^m z_r(t)$ is uniformly bounded away from $0$ and $\infty$ on $(0,t_0)$. Avoiding the finitely many isolated points of $\overline{\mathcal{E}^{\mathrm{irr}}(K)}$, we obtain $\At_K(t^{-S}Z(t),t)=0$ for all small $t>0$. If $j-S h$ attained its minimum $\nu$ on $\operatorname{supp}(\At_K)$ at a unique lattice point $(h_0,j_0)$, dividing $\At_K(t^{-S}Z(t),t)=0$ by $t^\nu$ would yield $c_{h_0,j_0}Z(t)^{h_0}+o(1)=0$ as $t\to 0^+$, contradicting $|Z(t)|\in[c_-^m,C_+^m]\subset(0,\infty)$. Hence $\mathcal{N}(\At_K)$ has a one-dimensional face of slope $S$. Since $\At_K\mid A_J$, Minkowski addition gives a side of $\mathcal{N}(A_J)$ of slope $S$, and~\cite[Theorem~3.4]{CCGLS1994} yields $S\in B(J)\cap\Q$.
\end{proof}

\begin{example}\label{ex:square-granny}
Let $T=T(2,3)$ be the right-handed trefoil, with $\At_T(L,M)=L M^6+1$, and let $\overline{T}=T(-2,3)$ be its mirror, with $\At_{\overline{T}}(L,M)=L M^{-6}+1$. Write $P_d^\eta=L M^d-\eta$. For the square knot $T\#\overline{T}$ and the granny knot $T\#T$, multiplying longitude eigenvalues on irreducible glued representations gives, up to Laurent units,
\[
  \At_{T\#\overline{T}} = P_6^- P_{-6}^- (L-1),\qquad
  \At_{T\#T} = P_6^- P_{12}^+,
\]
because taking one irreducible summand and one abelian summand recovers $P_{\pm6}^-$, whereas taking both summands irreducible multiplies $(-M^{-6})(-M^{6})=+1$ on $T\#\overline{T}$ (producing $L-1$ inside $\At_{T\#\overline{T}}$ itself) and $(-M^{-6})(-M^{-6})=+M^{-12}$ on $T\#T$. These two knots share the nonabelian factor $P_6^-$, yet neither ordinary $A$-polynomial divides the other (no ribbon concordance between them is posited). Thus sharing a binomial is weaker than divisibility. The example makes no assertion of divisibility of $U$ in either direction.
\end{example}

\section{Dehn filling, simplicial volume, and equality rigidity}\label{sec:volume}

Let $N$ be closed and oriented and $\rho\colon\pi_1N\to\PSL$. On an ordered triangulation choose one lift per vertex and assign it any point of $\HH^3$, extending equivariantly. The sum of oriented straight tetrahedron volumes computes $\vol(N,\rho)$, the pairing of the pulled-back signed volume cocycle with $[N]$ for the group given the discrete topology~\cite[\S2.5]{Dunfield1999},~\cite[\S2.1]{MaresNozakiTaniguchi2026}. The cocycle identity on each prism between two vertex assignments makes the difference a coboundary. In particular one may instead use the orbit of one point in the group cocycle. Its absolute value on any simplex is at most $v_3$. Taking the infimum of the norms of real fundamental cycles gives
\begin{equation}\label{eq:gromov-bound}
  |\vol(N,\rho)|\le v_3\|N\|.
\end{equation}
If $W$ is a compact oriented four-manifold with $\partial W=N_+\sqcup(-N_-)$ and $\rho$ extends to $\widehat{\rho}\colon\pi_1 W\to\PSL$, applying Stokes' theorem (the cocycle identity $\delta\omega_3=0$) to a relative fundamental chain for $[W,\partial W]$ yields $\vol(N_-,\widehat{\rho}|_{N_-})=\vol(N_+,\widehat{\rho}|_{N_+})$.

\begin{proof}[Proof of Theorem~\ref{thm:volume-rigidity}]
Every projective representation of this knot group lifts, since the obstruction lies in $H^2(X_K;\Z/2)=0$ and the hyperbolic exterior is aspherical. Projection of characters has finite fibers (the choices differ by sign characters), and the component through a lift of complete holonomy maps onto the canonical curve by finiteness and dimension~\cite[\S2.1 and proof of Theorem~3.1]{Dunfield1999}. Note first that if $K$ is a hyperbolic two-bridge knot, Proposition~\ref{prop:arcs} provides an infinite real arc of $\SU$ characters on the lifted canonical component in $\mathcal{X}_{\SL}(X_K)$, whose image under the finite projection to $\mathcal{X}_{\PSL}(X_K)$ gives infinitely many $\SO$ characters on $V_0$ (with $\sigma=\mathrm{id}$); the same holds whenever $S^3$ admits a Euclidean cone structure along $K$ of cone angle at most $\pi$ by Dix~\cite[Theorem~3.3.3 and Corollary~3.3.4]{Dix2024}.

\smallskip
\emph{Part~(1) and Part~(2).}
By Thurston's hyperbolic Dehn surgery theorem~\cite[Theorem~5.8.2]{Thurston1979}, for all slopes $\alpha=p/q$ outside a finite exceptional set $S_0$, the Dehn filling $X_K(\alpha)$ is a closed hyperbolic three-manifold whose positively oriented complete holonomy pulls back to an irreducible representation $\rho_\alpha\colon\pi_1 X_K\to\PSL$ satisfying $\vol(X_K(\alpha),\rho_\alpha)=\vol(X_K(\alpha))>0$. Moreover, as $\alpha\to\infty$, the characters $\chi(\rho_\alpha)$ converge in $\mathcal{X}_{\PSL}(X_K)$ to the complete hyperbolic character $\chi_{\mathrm{comp}}$ of $X_K$. Because $\chi_{\mathrm{comp}}$ is a smooth point of $\mathcal{X}_{\PSL}(X_K)$ belonging uniquely to the canonical curve $V_0$~\cite[proof of Theorem~3.1]{Dunfield1999}, all but finitely many $\chi(\rho_\alpha)$ lie on $V_0$. After enlarging $S_0$, in each remaining filling $X_K(\alpha)$, the filled surgery core is a closed geodesic of nontrivial holonomy, so the kernel of $\rho_\alpha|_{\pi_1(\partial X_K)}$ is generated precisely by the primitive class $p\mu_K+q\lambda_K$; distinct unoriented slopes $\alpha$ therefore yield distinct characters $\chi(\rho_\alpha)\in V_0$.

By Lemma~\ref{lem:generic-extension}(2), outside a finite subset $F\subset V_0$ every representation over $V_0\setminus F$ extends across the concordance exterior $Y$. Thus for all slopes $\alpha$ outside a finite set $S_1\supseteq S_0$, $\rho_\alpha$ extends to a homomorphism $\widehat{\rho}_\alpha\colon\pi_1 Y\to\PSL$. Form the compact oriented four-manifold with boundary
\[
  W_\alpha = Y \cup_{\partial_{\mathrm{side}}Y} (D^2\times S^1\times[0,1])
\]
by gluing $D^2\times S^1\times[0,1]$ along $\partial_{\mathrm{side}}Y\cong T^2\times[0,1]$ so that $\partial D^2\times\{\mathrm{pt}\}\times\{0\}$ attaches along $p\mu_K+q\lambda_K$. By Lemma~\ref{lem:exterior-topology}(1), $\partial D^2\times\{\mathrm{pt}\}\times\{1\}$ attaches along $p\mu_J+q\lambda_J$, so $W_\alpha$ is an oriented cobordism from $X_K(\alpha)$ to $X_J(\alpha)$ whose fundamental group is the quotient of $\pi_1 Y$ by the normal closure of $(i_K)_*(p\mu_K+q\lambda_K)$, by Seifert--van Kampen. Since $\rho_\alpha(p\mu_K+q\lambda_K)=1$, $\widehat{\rho}_\alpha$ descends to $\pi_1 W_\alpha$. Cobordism invariance of representation volume,~\eqref{eq:gromov-bound}, and the general Dehn-filling inequality for compact orientable three-manifolds with torus boundary of Bucher, Burger, Frigerio, Iozzi, Pagliantini, and Pozzetti~\cite[Corollary~1.4]{BucherEtAl2014} yield
\begin{align*}
  \vol(X_K(\alpha))
  &= \vol(X_K(\alpha),\rho_\alpha)
   = |\vol(X_J(\alpha),\widehat{\rho}_\alpha|_{X_J(\alpha)})| \\
  &\le v_3\|X_J(\alpha)\|
   \le v_3\|X_J\|,
\end{align*}
proving~\eqref{eq:filling-vol-bound} for arbitrary $J$. Letting $\alpha\to\infty$ and applying Thurston's Dehn surgery volume convergence $\lim_{\alpha\to\infty}\vol(X_K(\alpha))=\vol(K)$~\cite[Theorem~1A]{NeumannZagier1985} gives~\eqref{eq:cusp-vol-bound}.

\smallskip
\emph{Part~(3): Equality rigidity for hyperbolic $J$.}
If $J$ and $K$ are isotopic, then $\vol(K)=\vol(J)$ trivially. Conversely, assume that $J$ is hyperbolic and $\vol(K)=\vol(J)$. Write $\tau_\alpha=\widehat{\rho}_\alpha\circ(i_J)_*\colon\pi_1 X_J\to\PSL$, which factors through $\pi_1(X_J(\alpha))$. By Dunfield's filling lemma~\cite[Lemma~2.5.4]{Dunfield1999}, the cusped representation volume of $\tau_\alpha$ on $X_J$ satisfies $|\vol(X_J,\tau_\alpha)|=|\vol(X_J(\alpha),\widehat{\rho}_\alpha|_{X_J(\alpha)})|=\vol(X_K(\alpha))$, so $\lim_{\alpha\to\infty}|\vol(X_J,\tau_\alpha)|=\vol(K)=\vol(J)$. Choose a sequence of distinct slopes $\alpha_n\to\infty$ outside $S_1$; replacing $\tau_{\alpha_n}$ where necessary by $\gamma\mapsto c_0\tau_{\alpha_n}(\gamma)c_0^{-1}$ for a fixed orientation-reversing isometry $c_0\in\operatorname{Isom}(\HH^3)$ (which negates signed volume and preserves $\ker\tau_{\alpha_n}$) ensures $\lim_{n\to\infty}\vol(X_J,\tau_{\alpha_n})=+\vol(J)$.

Use rigidity at infinity for a nonuniform lattice in $\PSL$ in the $n=2$ formulation recalled by Savini~\cite[Introduction, pp.~1--2 of the preprint]{Savini2023}. There the Borel invariant is identified with Dunfield's representation volume and the convergence result of Francaviglia and Savini~\cite[Theorem~1.2]{FrancavigliaSavini2020} is stated in those terms. We use this identification, since the latter paper works with properly ending maps. No tetrahedral hypothesis is needed in rank two. Here $\pi_1 X_J$ is a torsion-free nonuniform lattice via positive complete holonomy. After passage to a subsequence there are isometries $g_n$ of $\HH^3$ such that $g_n\tau_{\alpha_n}g_n^{-1}$ converges pointwise to faithful complete holonomy $\rho_J^{\mathrm{comp}}$. Because $\tau_{\alpha_n}=\widehat{\rho}_{\alpha_n}\circ(i_J)_*$ vanishes on $\ker(i_J)_*$ for every $n$, every $\gamma\in\ker(i_J)_*$ satisfies $\rho_J^{\mathrm{comp}}(\gamma)=\lim_{n\to\infty} g_n\tau_{\alpha_n}(\gamma)g_n^{-1}=1$; faithfulness of $\rho_J^{\mathrm{comp}}$ forces $\gamma=1$. Thus $(i_J)_*\colon\pi_1 X_J\to\pi_1 Y$ is injective and hence (by Lemma~\ref{lem:exterior-topology}(2)) an isomorphism.

Following Agol~\cite[proof of Theorem~1.2]{Agol2022} and Dix~\cite[Lemma~3.1.2]{Dix2024}, consider the injective homomorphism $\varphi=(i_J)_*^{-1}\circ(i_K)_*\colon\pi_1 X_K\hookrightarrow\pi_1 X_J$, which by Lemma~\ref{lem:exterior-topology}(1) sends $(\mu_K,\lambda_K)$ to a conjugate of $(\mu_J,\lambda_J)$. Since $X_K$ and $X_J$ are hyperbolic knot exteriors, both are irreducible Haken manifolds and hence aspherical. Thus $\varphi$ is induced by a map of pairs $f\colon(X_K,\partial X_K)\to(X_J,\partial X_J)$ restricting to an orientation-preserving homeomorphism $\partial X_K\to\partial X_J$ carrying $(\mu_K,\lambda_K)$ to $(\mu_J,\lambda_J)$. Indeed the boundary restriction of a realizing map is homotopic in $X_J$ to the chosen torus map by asphericity, and one extends this homotopy over a collar. Naturality of the connecting isomorphism $H_3(X,\partial X;\Z)\xrightarrow{\cong}H_2(\partial X;\Z)$ shows that $f_*([X_K,\partial X_K])=+[X_J,\partial X_J]$, so $\deg(f)=1$.

We verify that $\varphi$ is surjective: let $p\colon(\widehat{X}_J,\partial\widehat{X}_J)\to(X_J,\partial X_J)$ be the connected covering space corresponding to $\varphi(\pi_1 X_K)\le\pi_1 X_J$, so $f$ lifts to $\hat{f}\colon(X_K,\partial X_K)\to(\widehat{X}_J,\partial\widehat{X}_J)$ with $p_*\hat{f}_*([X_K,\partial X_K])=[X_J,\partial X_J]\neq 0$. In particular $H_3(\widehat{X}_J,\partial\widehat{X}_J;\Z)\neq 0$. If the index $[\pi_1 X_J:\varphi(\pi_1 X_K)]$ were infinite, lifting a finite triangulation of $(X_J,\partial X_J)$ to $\widehat{X}_J$ would represent any relative $3$-cycle $c\in C_3(\widehat{X}_J,\partial\widehat{X}_J;\Z)$ as a finite formal sum of oriented $3$-simplices whose coefficients agree across every interior $2$-face; since $\operatorname{int}\widehat{X}_J$ is connected and has infinitely many $3$-simplices, $c=0$, contradicting $H_3(\widehat{X}_J,\partial\widehat{X}_J;\Z)\neq 0$. Hence the index $d=[\pi_1 X_J:\varphi(\pi_1 X_K)]$ is finite, and $1=\deg(f)=d\deg(\hat{f})$ forces $d=1$. Mostow--Prasad rigidity~\cite[Theorems~5.7.1--5.7.2]{Thurston1979} realizes this isomorphism by an isometry. Truncating corresponding cusps gives a homeomorphism inducing the specified peripheral map, since the stabilizer of a chosen cusp lift is its full peripheral group and is abelian. Its boundary degree is $+1$. In torus coordinates it is isotopic on a collar to the marked linear map, which extends over the meridional disks preserving core orientation. The resulting orientation-preserving homeomorphism of $S^3$ is isotopic to the identity, giving oriented knot isotopy.
\end{proof}

\begin{example}\label{ex:nonhyperbolic-equality}
Hyperbolicity of the upper knot $J$ in Theorem~\ref{thm:volume-rigidity}(3) cannot be omitted. Let $K$ be any hyperbolic two-bridge knot and $T$ any nontrivial torus knot, and write $-T$ for the reverse of the mirror of $T$. Because $T\#(-T)$ bounds a canonical ribbon disk in $B^4$, there is an oriented ribbon concordance $J:=K\#T\#(-T)\ge K$. Decomposing $X_J$ along the three incompressible tori separating the summands from the product of a three-holed disk with a circle into $X_K$, two Seifert-fibered torus-knot exteriors, and a Seifert-fibered composing space gives $\|X_J\|=\|X_K\|$ by amenable gluing~\cite[Theorem~1.3]{BucherEtAl2014} and~\cite[Corollary~6.5.3]{Thurston1979}. Hence $\vol(K)=v_3\|X_J\|$, even though $J$ is composite and not isotopic to $K$.
\end{example}

We next establish the additive volume bound for connected sums containing multiple hyperbolic two-bridge summands, completing the proof of Theorem~\ref{thm:connected-sums}.

\begin{proposition}\label{prop:additive-volume}
Let $K=H_1\#\cdots\#H_k\#K'$ in $S^3$, where $H_1,\ldots,H_k$ ($k\ge 1$) are hyperbolic two-bridge knots and $K'$ is any knot in $S^3$. For every oriented ribbon concordance $J\ge K$, one has $\sum_{r=1}^k\vol(H_r)\le v_3\|X_J\|$.
\end{proposition}

\begin{proof}
For each $1\le r\le k$, present $\pi_1 X_{H_r}=\langle a_r,b_r\mid w_r a_r=b_r w_r\rangle$ on upper-bridge meridians with $a_r=\mu_{H_r}$ oriented compatibly with $\mu_K$ (reversing both $a_r,b_r$ if needed, which preserves $x=\tr a_r$ and $z_r=\tr(a_r b_r)$), and let $\Phi_r(x,z_r)\in\Z[x,z_r]$ be the monic polynomial of degree $d_r=(p_r-1)/2$ from Proposition~\ref{prop:arcs}. Consider the affine variety $\mathcal{W}\subset(\C^*\setminus\{\pm1\})\times\C^{2k}$ of tuples $w=(M,z_1,\ldots,z_k,c_1,\ldots,c_k)$ satisfying
\begin{equation}\label{eq:glued-curve-eqs}
  \Phi_r(x,z_r)=0,\qquad
  (M-M^{-1})^2 c_r^2=(z_r-2)(z_r-x^2+2)\qquad(1\le r\le k),
\end{equation}
where $x=M+M^{-1}$. Since each $\Phi_r$ is monic in $z_r$ and $(M-M^{-1})^{-2}(z_r-2)(z_r-x^2+2)$ is regular on $(\C^*\setminus\{\pm1\})\times\C^k$, projection $\pi_M\colon\mathcal{W}\to\C^*\setminus\{\pm1\}$ is a finite morphism. Because $\mathcal{W}$ is cut out by $2k$ equations in $2k+1$ variables, every irreducible component of $\mathcal{W}$ has dimension at least $1$, and finiteness of $\pi_M$ implies that every irreducible component of $\mathcal{W}$ is a one-dimensional curve surjecting onto $\C^*\setminus\{\pm1\}$.

For $w\in\mathcal{W}$, define $u_r=(z_r-M^{-1}x)/(M-M^{-1})$ and assign
\begin{equation}\label{eq:balanced-pair}
  A_r(w)=\begin{pmatrix}M & 0 \\ 0 & M^{-1}\end{pmatrix},\qquad
  B_r(w)=\begin{pmatrix}u_r & c_r \\ -c_r & x-u_r\end{pmatrix}\qquad(1\le r\le k),
\end{equation}
while mapping $\pi_1 X_{K'}\to H_1(X_{K'};\Z)=\Z\langle\mu_{K'}\rangle\to\SL$ via $\mu_{K'}\mapsto\operatorname{diag}(M,M^{-1})$. By~\eqref{eq:unitary-discriminant} and~\eqref{eq:glued-curve-eqs}, $\det B_r(w)=u_r(x-u_r)+c_r^2=1$. On each irreducible component $\mathcal{W}_0$ of $\mathcal{W}$, surjectivity of $\pi_M|_{\mathcal{W}_0}$ provides an open unit-circle arc of $M$ near $i$ ($|x|<\varepsilon=\min_r\varepsilon_r$) over which every point of $\mathcal{W}_0$ has $x^2-2<z_r<2$, hence $c_r\in\R\setminus\{0\}$ and $(A_r(w),B_r(w))\in\SU^2$ realizing an irreducible character of $\pi_1 X_{H_r}$ by the trace argument of Lemma~\ref{lem:arc-realization} (either sign of the off-diagonal parameter works). In particular $w_r(A_r,B_r)A_r=B_r w_r(A_r,B_r)$ holds on an infinite subset of $\mathcal{W}_0$, hence identically on $\mathcal{W}_0$ by Zariski continuity. Since all summands send their meridians to $\operatorname{diag}(M,M^{-1})$,~\eqref{eq:balanced-pair} amalgamates to a regular morphism $\Psi\colon\mathcal{W}\to R_{\SL}(X_K)$.

Choose lifts of the positively oriented complete holonomies $\rho_r^{\mathrm{comp}}$ with meridian trace $+2$, twisting by a sign character as necessary. Write $z_{r,0}^+$ for their product traces. They differ from $2$, since two trace-two parabolics with product trace two have a common fixed point, contrary to irreducibility.

We justify the required analytic branches at $x=2$. Suppress $r$, and write $p=2d+1$. From~\eqref{eq:riley-x0}, pairing mutually inverse roots of $t^p=-1$ except $-1$ gives
\[
 t^d\Phi(0,t+t^{-1})=(t^p+1)/(t+1).
\]
Modulo two the right side is squarefree since $p$ is odd. The polynomial $\Phi(0,z)$ thus has no repeated root modulo two, as any such root would give a repeated nonzero root after substitution. Since $\Phi(2,z)\equiv\Phi(0,z)\pmod 2$ and both are monic, the discriminant at $2$ is odd. The implicit function theorem gives $z_r^+(u)$ with $\Phi_r(x(u),z_r^+(u))=0$ for $M=e^{u/2}$, $x(u)=M+M^{-1}$. Uniqueness makes it even, so $z_r^+(u)=z_{r,0}^++O(u^2)$. Taking the analytic numerator square root with value $z_{r,0}^+-2$ at zero, we obtain
\[
  c_r^+(u) := \frac{\sqrt{(z_r^+(u)-2)(z_r^+(u)-x(u)^2+2)}}{e^{u/2}-e^{-u/2}}
  = \frac{z_{r,0}^+-2}{u} + O(u)
\]
is single-valued analytic and nonzero on $0<|u|<\delta$. The connected analytic curve of points
\[
  w^+(u)=\bigl(e^{u/2},z_1^+(u),\ldots,z_k^+(u),c_1^+(u),\ldots,c_k^+(u)\bigr)\qquad(0<|u|<\delta)
\]
lies by the identity principle (the preimages of the finitely many components are analytic subsets of a connected punctured disk) in a single irreducible one-dimensional component $\mathcal{W}^+\subset\mathcal{W}$. Its Zariski closure $\Gamma^+=\overline{\Psi(\mathcal{W}^+)}\subset R_{\SL}(X_K)$ is an irreducible algebraic curve (as $\tr\rho(\mu_K)=M+M^{-1}$ is nonconstant) containing infinitely many $\SU$ representations over the arc $|x|<\varepsilon$. By Lemma~\ref{lem:generic-extension}(1), all but finitely many representations on $\Gamma^+$ extend to $R_{\SL}(Y)$ and project to $R_{\PSL}(Y)$.

Put $\widetilde{\rho}(u)=\Psi(w^+(u))$. In each summand the longitude commutes with a diagonal meridian of distinct eigenvalues, hence is diagonal. To control the limit, choose either square root $\alpha_{r,u}=\sqrt{c_r^+(u)}$ pointwise and conjugate the pair~\eqref{eq:balanced-pair} by
\begin{equation}\label{eq:cusp-conjugator}
  P_{r,u}=\begin{pmatrix}\alpha_{r,u} & \beta_{r,u} \\ 0 & \alpha_{r,u}^{-1}\end{pmatrix}\in\SL,\qquad
  \beta_{r,u}=\frac{\alpha_{r,u}(u_r(u)-1)}{c_r^+(u)}.
\end{equation}
Direct matrix multiplication using $\alpha_{r,u}^2=c_r^+$, $\beta_{r,u}/\alpha_{r,u}=(u_r-1)/c_r^+$, $\det B_r=1$, and $(M-M^{-1})u_r=z_r^+-1-M^{-2}$ yields the closed forms
\begin{align}
  P_{r,u}A_r P_{r,u}^{-1}
    &=\begin{pmatrix}M & 1+M-M^{-1}+M^{-2}-z_r^+ \\ 0 & M^{-1}\end{pmatrix}
    \to
    \begin{pmatrix}1 & 2-z_{r,0}^+ \\ 0 & 1\end{pmatrix}, \label{eq:pa-limit}\\
  P_{r,u}B_r P_{r,u}^{-1}
    &=\begin{pmatrix}1 & 2-M-M^{-1} \\ -1 & M+M^{-1}-1\end{pmatrix}
    \to
    \begin{pmatrix}1 & 0 \\ -1 & 1\end{pmatrix} \label{eq:pb-limit}
\end{align}
as $u\to0$. These holomorphic pairs at zero have the prescribed three traces and are irreducible there, so give the chosen positive complete lifts up to conjugacy. It is the peripheral group that fixes $\infty$. In particular the longitude trace tends to $-2$ by~\cite[Corollary~2.4]{Calegari2006}. The first diagonal entry of the longitude is unchanged by the triangular conjugation, so it extends holomorphically with value $-1$. Write the original longitude as $-\operatorname{diag}(e^{v_r(u)/2},e^{-v_r(u)/2})$ with $v_r(0)=0$. The triples at $\pm u$ agree and the pairs remain irreducible. The conjugacy interchanges meridian eigenlines, so $v_r(-u)=-v_r(u)$. Because $P_{r,u}\widetilde{\rho}_r(u)(a_r)P_{r,u}^{-1}$ and $-P_{r,u}\widetilde{\rho}_r(u)(\lambda_{H_r})P_{r,u}^{-1}$ are commuting upper-triangular matrices with upper-right ratio $(e^{v_r(u)/2}-e^{-v_r(u)/2})/(e^{u/2}-e^{-u/2})$, letting $u\to 0$ identifies $v'_r(0)=\tau_r$ with the parabolic cusp shape of the positively oriented complete hyperbolic structure on $X_{H_r}$, in agreement with~\cite[Lemma~4.1]{NeumannZagier1985}. Since all $X_{H_r}\subset S^3$ carry the induced orientation of $S^3$ and the same boundary orientation convention for $(\mu_{H_r},\lambda_{H_r})$, all imaginary parts $\operatorname{Im}\tau_r$ are nonzero and share the same strict sign. Hence $\tau=\sum_{r=1}^k\tau_r$ satisfies $|\operatorname{Im}\tau|=\sum_{r=1}^k|\operatorname{Im}\tau_r|>0$.

On $\pi_1 X_K$, $\widetilde{\rho}(u)(\lambda_K)=(-1)^k\operatorname{diag}(e^{g(u)/2},e^{-g(u)/2})$ where $g(u)=\sum_{r=1}^k v_r(u)=\tau u+O(u^3)$ (as $\widetilde{\rho}(u)(\lambda_{K'})=I$). Since $\operatorname{Im}\tau\neq 0$, $\Z+\Z\tau$ is a discrete lattice in $\C$. Put $D=p+q\tau$. Since $|q/D|\le1/|\operatorname{Im}\tau|$, on a fixed small disk the term $(q/D)(g(u)-\tau u)$ is bounded by $|u|/4$. For large $|D|$, Rouch\'e's theorem applied to
\[
 u+(q/D)(g(u)-\tau u)-2\pi i/D
\]
gives one root in that disk. It is nonzero, has size $O(|D|^{-1})$ by the same bound, and substitution gives $u_{p,q}=2\pi i/D+O(|D|^{-3})$. Projecting $\widetilde{\rho}(u_{p,q})$ to $\rho_\alpha\colon\pi_1 X_K\to\PSL$ ($\alpha=p/q$) gives $\rho_\alpha(\mu_K)^p\rho_\alpha(\lambda_K)^q=1\in\PSL$. The scalar sign disappears projectively. Because $M(u)$ is locally injective and $u_{p,q}\to 0$ as $p^2+q^2\to\infty$, $u_{p,q}$ avoids the finitely many nonzero values of $u$ at non-extendible points of $\Gamma^+$ for all sufficiently long slopes $\alpha$, so $\rho_\alpha$ extends to $\widehat{\rho}_\alpha\colon\pi_1 Y\to\PSL$. As in the proof of Theorem~\ref{thm:volume-rigidity}(1), surgery along $C$ yields
\begin{equation}\label{eq:glued-filling-bound}
  |\vol(X_K(\alpha),\rho_\alpha)|
  = |\vol(X_J(\alpha),\widehat{\rho}_\alpha|_{X_J(\alpha)})|
  \le v_3\|X_J(\alpha)\|
  \le v_3\|X_J\|.
\end{equation}

To pass to the limit in~\eqref{eq:glued-filling-bound}, we give a vertex calculation that also works when the gluing tori compress after filling. The closed volume calculation at the beginning of this section permits ideal vertices. Use signed volume, zero on repeated vertices. The five-point cocycle identity still holds. For distinct points approximate the ideal points by finite ones. Continuity here follows, for instance, in the Klein ball by cutting off disjoint caps at the ideal vertices. In a cap, at normal depth $s$ measured from a tangent plane at the nearby vertex's radial endpoint, the horizontal section has Euclidean area $O(s^2)$, uniformly: the other vertices have depth bounded below and the nearby vertex lies on the normal. Hence the distance to the sphere is comparable to $s$, and the Klein volume density $(1-|x|^2)^{-2}$ gives a tail of order the cap depth. On the remaining compact set use ordinary convergence of volumes of convex hulls, with sign. For repetitions use identical approximants for identical points. The same prism identity as before now compares any equivariant choice, finite or ideal, with the finite calculation. This argument requires no continuity when distinct ideal points collide.

Write $M_\alpha=X_K(\alpha)$ as a central piece $Q_\alpha$ with each $X_{H_r}$ attached by its one boundary torus. In the connected-sum construction the composing piece is a disk with one hole per nontrivial summand, times the meridian circle. Indeed drilling the parallel strands in a solid torus gives this product, with the strand exteriors replaced by the summand exteriors. With just one summand take a torus collar. Include in $Q_\alpha$ the outer filling solid torus and $X_{K'}$ if $K'$ is nontrivial. Use paths in the product to base the summands as in the meridional amalgamation. The product group is generated by the meridian and loops around the holes, the individual longitudes. All their images are diagonal, as is the image from $K'$. Filling adds no generator. In particular $\rho_\alpha(\pi_1 Q_\alpha)$ fixes $\infty$.

Triangulate each summand core once, add a product collar to its boundary by subdividing ordered triangle prisms, and extend over $Q_\alpha$. In the universal cover of $M_\alpha$ send all vertices of one based lift component of $Q_\alpha$ to $\infty$, and use equivariance on its translates. This is well defined since the stabilizer is the image of $\pi_1 Q_\alpha$. Thus $Q_\alpha$ contributes zero. For each interior vertex of $X_{H_r}$ choose a lift using fixed paths from its based boundary, and assign it $P_{r,u}^{-1}(0,1)$ in upper half-space, with $u=u_{p,q}$. Pull the assignment back to the universal cover of the summand by the based lift of inclusion. Only equivariance is needed here, with no injectivity assumption on its map of groups.

Apply $P_{r,u}$ separately on each summand. It fixes $\infty$ and preserves signed volume. The chosen interior lifts now have value $(0,1)$, and every vertex of the based outer boundary lift has value $\infty$. The other values are their translates by the conjugated summand representation. Each collar prism contributes exactly the signed cone on its inner triangle, since the other tetrahedra have repeated outer values. The resulting fixed finite list of tetrahedra, each with at most one ideal vertex, converges in signed volume by~\eqref{eq:pa-limit}--\eqref{eq:pb-limit} and the continuity argument above (repeated finite vertices cause no problem).

For the limiting complete representation this sum equals $+\vol(H_r)$. Straighten the core simplices equivariantly, compatibly on faces, and extend along geodesic rays toward the assigned ideal points in each end. The signed integral is exactly the core sum plus the cones. This is a pseudo-developing map as in~\cite[Definition~2.5 and Theorem~4.9]{Francaviglia2004}, so it gives the same volume as the positively oriented developing map with horospherical cusp sections. Compare also~\cite[\S2.5, proof of Lemma~2.5.3]{Dunfield1999}. Summing with the induced orientations proves
\[
 \lim_{p^2+q^2\to\infty}\vol(X_K(p/q),\rho_{p/q})=\sum_{r=1}^k\vol(H_r).
\]
The bound follows from~\eqref{eq:glued-filling-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:connected-sums}(1)(c) and~(2)]
Part~(2) is Proposition~\ref{prop:additive-volume}. For part~(1)(c), nontrivial two-bridge knots are hyperbolic or torus knots~\cite[Introduction, p.~1]{BrittenhamWu2001}. Torus exteriors and composing products are Seifert fibered and have zero relative simplicial volume. A hyperbolic summand contributes its volume divided by $v_3$~\cite[Corollary~6.5.3 and Lemma~6.5.4]{Thurston1979}. For $m>1$ the $m$ attaching tori are incompressible on both sides (each knot is nontrivial and each base boundary circle is essential), so the gluing is compatible in~\cite[Theorem~1.3]{BucherEtAl2014} and the contributions add. For $m=1$ no gluing is needed. Thus $v_3\|X_K\|$ is the sum of the hyperbolic volumes. Use part~(2) when there is a hyperbolic summand and nonnegativity otherwise.
\end{proof}

\begin{remark}\label{rem:closed-cobordism}
For a ribbon rational homology cobordism $W$ between closed oriented three-manifolds $N_-$ and $N_+$ (built from $N_-\times[0,1]$ using only four-dimensional $1$- and $2$-handles~\cite[Definition~1.1]{DLVW2022}), the same mechanism as in Mares, Nozaki, and Taniguchi~\cite[Theorem~1.3 and Remark~1.4]{MaresNozakiTaniguchi2026} yields $|\vol(N_-,\sigma\rho)|\le v_3\|N_+\|$ for every homomorphism $\rho\colon\pi_1 N_-\to\SO$ and every $\sigma\in\Aut(\C)$: extend $\rho$ to $\widehat{\rho}\colon\pi_1 W\to\SO$ by~\cite[Proposition~2.1]{DLVW2022}, apply $\sigma$ to the entire extension $\widehat{\rho}\colon\pi_1 W\to\PSL$, and pair with the boundary fundamental classes. In particular, $\vol(N_-)\le v_3\|N_+\|$ whenever $N_-$ is hyperbolic with holonomy $\sigma\rho$. (For $+1/2$-surgery on the mirror of $5_2$, Mares, Nozaki, and Taniguchi~\cite[Theorem~1.2]{MaresNozakiTaniguchi2026} establish this lower bound across arbitrary smooth integral homology cobordisms via instanton Floer theory.)
\end{remark}

\section{Adequate diagrams, signed crossings, and Turaev genus}\label{sec:crossings}

We turn finally to the diagrammatic complexity bounds of Theorem~\ref{thm:crossings-turaev}. We follow the diagram and Khovanov grading conventions of Dasbach and Lowrance~\cite[\S2--\S3]{DasbachLowrance2020}.

\begin{definition}\label{def:adequacy-turaev}
Let $D$ be a connected planar diagram of an oriented knot $K\subset S^3$, with $p(D)$ positive crossings, $m(D)$ negative crossings, total crossing count $c(D)=p(D)+m(D)$, and writhe $w(D)=p(D)-m(D)$.
\begin{enumerate}
\item Use the $A$-resolution for the oriented smoothing at a positive crossing and the other smoothing at a negative crossing. The $B$-resolution is complementary~\cite[\S2]{DasbachLowrance2020}. Write $a(D)$ and $b(D)$ for the numbers of disjoint circles in the all-$A$ state and all-$B$ state of $D$.
\item The diagram $D$ is \emph{$A$-adequate} if changing any single crossing from its $A$-resolution to its $B$-resolution strictly decreases the number of circles from $a(D)$ to $a(D)-1$ (equivalently, no crossing in the all-$A$ state connects a circle to itself). Symmetrically, $D$ is \emph{$B$-adequate} if changing any single crossing from the all-$B$ state to an $A$-resolution merges two distinct circles, and $D$ is \emph{adequate} if it is both $A$-adequate and $B$-adequate. (Every reduced alternating diagram is adequate, as its two state graphs are dual planar checkerboard graphs without self-loops.)
\item Cobording the all-$A$ circles to the all-$B$ circles across one saddle at each crossing and capping all $a(D)+b(D)$ circles by disks produces the closed connected orientable Turaev surface of $D$, of genus
\begin{equation}\label{eq:turaev-surface-genus}
  g(D)=\frac{2+c(D)-a(D)-b(D)}{2}\in\Z_{\ge 0}
\end{equation}
\cite[(3.1)]{DasbachLowrance2020}. The \emph{crossing number} $c(K)$ and \emph{Turaev genus} $g_T(K)$ are the minima of $c(D)$ and $g(D)$, respectively, over all diagrams $D$ of $K$; in particular $g_T(K)=0$ if and only if $K$ is alternating.
\end{enumerate}
\end{definition}

Let $\Kh^{i,j}(K;\Z)$ denote the unreduced integral Khovanov homology of $K$ in homological degree $i$ and quantum degree $j$, and define the diagonal grading $\delta=2i-j$.

\begin{lemma}\label{lem:khovanov-bounds}
Let $D$ be a diagram of a knot $K$ with counts $(p,m,a,b)=(p(D),m(D),a(D),b(D))$.
\begin{enumerate}
\item One has $a\equiv 1+p\pmod{2}$ and $b\equiv 1+m\pmod{2}$.
\item Every bidegree $(i,j)\in\Z^2$ with $\Kh^{i,j}(K;\Z)\neq 0$ satisfies
\begin{align}
  -m &\le i \le p, \label{eq:i-bound}\\
  p-2m-a &\le j \le 2p-m+b, \label{eq:j-bound}\\
  a-p-2 &\le \delta \le m-b+2. \label{eq:delta-bound}
\end{align}
\item If $D$ is $A$-adequate, then $\Kh^{-m,p-2m-a}(K;\Z)\neq 0$ (attaining the lower bounds in~\eqref{eq:i-bound} and~\eqref{eq:j-bound}) and the minimum of $\delta=2i-j$ over nonzero groups $\Kh^{i,j}(K;\Z)$ equals $a-p-2$ (attaining the lower bound in~\eqref{eq:delta-bound}). Symmetrically, if $D$ is $B$-adequate, then $\Kh^{p,2p-m+b}(K;\Z)\neq 0$ and the maximum of $\delta=2i-j$ over nonzero groups $\Kh^{i,j}(K;\Z)$ equals $m-b+2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), smoothing all $c=p+m$ crossings of the one-component knot diagram $D$ according to orientation produces $s_{\mathrm{Seif}}$ Seifert circles bounding a canonical Seifert surface of Euler characteristic $s_{\mathrm{Seif}}-c=1-2g_{\mathrm{Seif}}$, whence $s_{\mathrm{Seif}}\equiv 1+p+m\pmod{2}$. At each positive crossing the oriented smoothing is the $A$-resolution, whereas at each of the $m$ negative crossings switching from the oriented smoothing to the $A$-resolution reconnects two planar arcs in $S^2$ and changes the number of planar circles by $\pm1$. Hence $a\equiv s_{\mathrm{Seif}}+m\equiv 1+p\pmod{2}$, and mirroring gives $b\equiv 1+m\pmod{2}$.

For~(2), a state $s$ with $r$ $B$-resolutions ($0\le r\le p+m$) has homological degree $i=r-m$, proving~\eqref{eq:i-bound}. Because each single resolution change alters the number of circles by $\pm1$, the circle count $|s|$ satisfies $|s|\le a+r$ and $|s|\le b+(p+m-r)$. On $V^{\otimes|s|}$ with $V=\Z\langle\mathbf{1},x\rangle$ ($\deg\mathbf{1}=+1$, $\deg x=-1$), the quantum degree $j=i+(p-m)+(\text{sum of }\pm1\text{ labels})$ satisfies
\begin{align*}
  j &\ge (r-m)+(p-m)-|s| \ge r+p-2m-(a+r) = p-2m-a,\\
  j &\le (r-m)+(p-m)+|s| \le r+p-2m+(b+p+m-r) = 2p-m+b,
\end{align*}
proving~\eqref{eq:j-bound}. The diagonal support estimate~\eqref{eq:delta-bound} is Dasbach and Lowrance~\cite[Theorem~3.1]{DasbachLowrance2020}.

For~(3), when $D$ is $A$-adequate, Khovanov's all-$A$ cycle $x^{\otimes a}$ in $(i,j)=(-m,p-2m-a)$ survives as a nontrivial homology class in $\Kh^{-m,p-2m-a}(K;\Z)$ by~\cite[(2.1) and Theorem~2.4]{DasbachLowrance2020}. Its diagonal degree is $2(-m)-(p-2m-a)=a-p$, and by~\cite[Theorem~4.1]{DasbachLowrance2020} the minimum diagonal grading of a nonzero class in $\Kh(K;\Z)$ is $a-p-2$. For $B$-adequacy apply the other halves of the same Theorems~2.4 and 4.1 directly. They give $i_{\max}=p$, $j_{\max}=2p-m+b$ and $\delta_{\max}=m-b+2$. This avoids any torsion issue in integral mirror duality (compare their equation~(2.2)).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:crossings-turaev}]
\emph{Part~(1).}
By Lemma~\ref{lem:khovanov-bounds}(1) applied to $D$ and $E$, $\Delta p-\Delta a=(p(E)-a(E))-(p(D)-a(D))$ and $\Delta m-\Delta b=(m(E)-b(E))-(m(D)-b(D))$ are differences of odd integers, hence even, so both middle quantities in~\eqref{eq:adequate-differences} are integers.

By Levine and Zemke~\cite[Theorem~1]{LevineZemke2019}, the oriented ribbon concordance $J\ge K$ induces a split injection $\Kh^{i,j}(K;\Z)\hookrightarrow\Kh^{i,j}(J;\Z)$ in every bidegree $(i,j)\in\Z^2$. Consequently, the extreme gradings $j_{\min}$, $\delta_{\min}$, $j_{\max}$, and $\delta_{\max}$ attained on $\Kh(K;\Z)$ in Lemma~\ref{lem:khovanov-bounds}(3) must satisfy the general diagram bounds~\eqref{eq:j-bound}--\eqref{eq:delta-bound} for $E$:
\begin{align*}
  p(E)-2m(E)-a(E) &\le p(D)-2m(D)-a(D),\\
  a(E)-p(E)-2 &\le a(D)-p(D)-2,\\
  2p(D)-m(D)+b(D) &\le 2p(E)-m(E)+b(E),\\
  m(D)-b(D)+2 &\le m(E)-b(E)+2.
\end{align*}
Rearranging the first two rows gives $0\le\Delta p-\Delta a\le 2\Delta m$ (using only $A$-adequacy of $D$), and rearranging the last two rows gives $0\le\Delta m-\Delta b\le 2\Delta p$ (using only $B$-adequacy of $D$), establishing~\eqref{eq:adequate-differences}. In particular $\Delta m\ge 0$ and $\Delta p\ge 0$. Adding the two inequalities in~\eqref{eq:adequate-differences} and comparing with~\eqref{eq:turaev-surface-genus} gives
\[
  0 \le \frac{\Delta p-\Delta a}{2}+\frac{\Delta m-\Delta b}{2}
    = g(E)-g(D)
    \le \Delta m+\Delta p = c(E)-c(D).
\]
Applying these inequalities first to the product ribbon concordance $K\ge K$ shows that $D$ simultaneously minimizes crossing number and Turaev genus for $K$: $c(D)=c(K)$ and $g(D)=g_T(K)$. Returning to $J\ge K$, choosing $E$ to minimize $g(E)$ gives $0\le g_T(J)-g_T(K)$, while choosing $E$ to minimize $c(E)$ gives $g_T(J)-g_T(K)\le g(E)-g(D)\le c(E)-c(D)=c(J)-c(K)$, proving~\eqref{eq:turaev-crossing}. When $K$ is alternating, a reduced alternating diagram $D$ is adequate with $g(D)=0$, so $g_T(K)=0$ and $c(J)\ge c(K)+g_T(J)$.

Suppose now that $c(J)=c(K)$, and let $E$ be any minimal-crossing diagram of $J$, so $\Delta c=\Delta p+\Delta m=0$. Because $\Delta p\ge 0$ and $\Delta m\ge 0$, we obtain $\Delta p=\Delta m=0$, and~\eqref{eq:adequate-differences} then forces $\Delta a=\Delta b=0$. By Lemma~\ref{lem:khovanov-bounds}(3) and Levine--Zemke injectivity, $\Kh^{-m(E)}(J;\Z)\supseteq\Kh^{-m(D)}(K;\Z)\neq 0$ and $\Kh^{p(E)}(J;\Z)\supseteq\Kh^{p(D)}(K;\Z)\neq 0$. In the Khovanov cube of $E$, the lowest chain group $C^{-m(E)}(E)=V^{\otimes a(E)}$ comes from the single all-$A$ state $s_A$, and the first differential $d^{-m(E)}\colon V^{\otimes a(E)}\to\bigoplus_{r=1}^{c(E)} C(s_r)$ has $r$-th coordinate $\pm d_r$ induced by changing crossing $r$ from $A$ to $B$. If $E$ failed $A$-adequacy at some crossing $r_0$, changing $r_0$ would split one circle of $s_A$ into two circles of $s_{r_0}$, making $d_{r_0}=\Delta_V\otimes\mathrm{id}_V^{\otimes(a(E)-1)}$ where $\Delta_V(\mathbf{1})=\mathbf{1}\otimes x+x\otimes\mathbf{1}$ and $\Delta_V(x)=x\otimes x$. Because the counit $\varepsilon\colon V\to\Z$ ($\varepsilon(\mathbf{1})=0,\varepsilon(x)=1$) satisfies $(\varepsilon\otimes\mathrm{id}_V)\circ\Delta_V=\mathrm{id}_V$, $d_{r_0}$ is split injective, forcing $\ker(d^{-m(E)})\subseteq\ker(d_{r_0})=0$ and $\Kh^{-m(E)}(J;\Z)=0$, a contradiction. Symmetrically, the top chain group $C^{p(E)}(E)=V^{\otimes b(E)}$ comes from the single all-$B$ state $s_B$, with incoming differential $d^{p(E)-1}=\sum_{r=1}^{c(E)}\pm d'_r\colon\bigoplus_{r=1}^{c(E)}C(s'_r)\to V^{\otimes b(E)}$. If $E$ failed $B$-adequacy at some crossing $r_1$, changing $r_1$ from $B$ to $A$ would split one circle of $s_B$ into two circles of $s'_{r_1}$, so moving forward from $s'_{r_1}$ to $s_B$ merges them via multiplication $m_V\otimes\mathrm{id}_V^{\otimes(b(E)-1)}$; since the unit $\eta(1)=\mathbf{1}$ satisfies $m_V\circ(\eta\otimes\mathrm{id}_V)=\mathrm{id}_V$, $d'_{r_1}$ is already surjective onto $V^{\otimes b(E)}$, forcing $\Kh^{p(E)}(J;\Z)=0$, a contradiction. Thus $E$ is adequate.

\smallskip
\emph{Part~(2).}
If $K$ is a nontrivial two-bridge knot and $J\ge K$ is a Montesinos knot without $1/0$-tangles, then $B(K)\subseteq B(J)\cap\Q$ by Theorem~\ref{thm:connected-sums}(1)(b) (with $m=1$), since every slope of $K$ is finite. We discard any meridional slope of $J$ when taking its diameter, as in~\cite[\S1]{IchiharaMizushima2008}. Combining Mattman, Maybrun, and Robinson~\cite[Theorem~1]{MattmanMaybrunRobinson2008} ($2c(K)=\diam B(K)$) with Ichihara and Mizushima~\cite[Theorem~1.1]{IchiharaMizushima2008} ($\diam B(J)\le 2c(J)$ for Montesinos knots without $1/0$-tangles) gives $2c(K)=\diam B(K)\le\diam B(J)\le 2c(J)$.
\end{proof}

Even when $K$ admits no adequate diagram, subtracting the extreme bounds in~\eqref{eq:j-bound} and~\eqref{eq:delta-bound} yields an unconditional constraint on $g_T(J)$ and $c(J)$ from the quantum and diagonal spans $\spanop_j\Kh(K;\Z)=j_{\max}(K)-j_{\min}(K)$ and $\spanop_\delta\Kh(K;\Z)=\delta_{\max}(K)-\delta_{\min}(K)$.

\begin{corollary}\label{cor:khovanov-span-bounds}
For every oriented ribbon concordance $J\ge K$ of knots in $S^3$,
\begin{equation}\label{eq:span-inequality}
  \tfrac12\spanop_\delta\Kh(K;\Z)-1
  \le g_T(J)
  \le c(J)+1-\tfrac12\spanop_j\Kh(K;\Z).
\end{equation}
\end{corollary}

\begin{proof}
By Levine--Zemke injectivity~\cite[Theorem~1]{LevineZemke2019}, $\spanop_\delta\Kh(K;\Z)\le\spanop_\delta\Kh(J;\Z)$ and $\spanop_j\Kh(K;\Z)\le\spanop_j\Kh(J;\Z)$. For any diagram $E$ of $J$,~\eqref{eq:delta-bound} gives $\spanop_\delta\Kh(J;\Z)\le(m(E)-b(E)+2)-(a(E)-p(E)-2)=2g(E)+2$; minimizing $g(E)$ proves the lower bound in~\eqref{eq:span-inequality}. Similarly,~\eqref{eq:j-bound} and~\eqref{eq:turaev-surface-genus} give $\spanop_j\Kh(J;\Z)\le(2p(E)-m(E)+b(E))-(p(E)-2m(E)-a(E))=c(E)+(a(E)+b(E))=2c(E)+2-2g(E)$; choosing $E$ crossing-minimal ($c(E)=c(J)$ and $g_T(J)\le g(E)$) yields $g_T(J)\le g(E)\le c(J)+1-\frac12\spanop_j\Kh(K;\Z)$.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

For two inputs we inspected the external Lean sources in the library {\small\ttfamily quantum-topology} at commit {\small\ttfamily 4934c65}. The boundary-slope result in {\small\ttfamily APolynomial} is
{\small\ttfamily exists\_\allowbreak isIdealPoint\_\allowbreak hasBoundarySlope\_\allowbreak of\_\allowbreak isNewtonSide\_\allowbreak proved}.
It uses a framed peripheral pair and the ordinary polynomial. Applying it here would require a comparison with the Laurent and enhanced conventions. In {\small\ttfamily FurtherTheorems.\allowbreak RibbonConcordance}, the declaration
{\small\ttfamily exists\_\allowbreak prod\_\allowbreak addEquiv\_\allowbreak khovanovHomologyPart\_\allowbreak proved}
concerns a ribbon movie for links in $\R^3$ and a splitting in each bidegree. A formal application would require the movie and grading comparison. We did no kernel replay.

The private review materials contain the Python control script and fixed planar codes, with no public deposit asserted. The checks use standard-library Python and are independent of the deductions above.
\begin{enumerate}
\item Exact rational computations for $2{,}172$ coprime pair and sign choices with $2\le p<q\le61$ gave maximum deviation $5/12$ at $(3,4)$ in~\eqref{eq:angle-gap}. They include the class change for $T(7,8)$. A floating-point check of~\eqref{eq:riley-x0} used $1{,}099$ roots over $106$ odd coprime parameter choices $0<q<p\le31$.
\item Peripheral tests include the binomial products in Example~\ref{ex:square-granny}, eigenline and framing errors at the trefoil pair $(-1/64,2)$, and the formal vertical example in Remark~\ref{rem:vertical-control}. For $4_1\#5_2$ and $1/n$ with $n=5,10,25,50$ the maximum reported projective residual was $1.14\cdot10^{-13}$. A separate conjugation check of~\eqref{eq:pa-limit}--\eqref{eq:pb-limit} had error below $10^{-14}$.
\item For eleven diagram codes the script checks the differential square and computes bigraded ranks over $\mathbb F_2$. The trefoil code has three negative crossings. In particular the positive eight-crossing code for $T(3,4)$ fails $B$-adequacy and has no homology in degree eight. Six proposed comparisons test necessary rank and diagram inequalities. These checks certify neither ribbon concordances nor the integral maps. Another $4{,}361$ tests concern arithmetic tuples, without assuming diagram realizability.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}